\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{maincorollary}[maintheorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\U}{\mathbb{U}}
\newcommand{\Qlaw}{\mathbb{Q}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dif}{\mathrm{d}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\pmk}{\mathfrak{m}}
\newcommand{\Ent}{\mathsf{H}}
\newcommand{\Fac}{\mathcal{F}}
\newcommand{\jc}{\bar{\jmath}}
\DeclareMathOperator{\Col}{Col}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\homm}{hom}

\newcommand{\op}{\mathrm{op}}
\newcommand{\Nr}{\mathcal N}
\newcommand{\OF}[1]{\cite[#1]{OF}}
\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}
\newcommand{\leanrepository}{\url{https://github.com/emmavine/asymptotic-combinatorics}}
\newcommand{\TFdoi}{\href{https://doi.org/10.5281/zenodo.25601442}{doi:10.5281/zenodo.25601442}}
\newcommand{\TF}[1]{\cite[#1]{TF}}
\newcommand{\rowP}{\rho}
\newcommand{\jj}{\mathfrak m_2}
\newtheorem{theorem}[lemma]{Theorem}

\pdftrailerid{}
\hypersetup{pdftitle={An asymptotic formula for the number of Hamiltonian decompositions of the complete graph},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[Counting Hamiltonian decompositions]{An asymptotic formula for the number of\\ Hamiltonian decompositions of the complete graph}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
A Hamiltonian decomposition of the complete graph $K_{2n+1}$ is a partition of its edges into $n$ Hamilton cycles. We prove that the number of Hamiltonian decompositions with numbered cycles is
\[
 (1+o(1))\,\e^{-5/12}\,\bigl((2n)!\bigr)^{n}\Bigl(\frac{n!}{n^n}\Bigr)^{2n+1}.
\]
The logarithm of this number was known to first order from work of Glebov, Luria and Sudakov. The proof follows the method of our articles on one-factorizations and $2$-factorizations: a uniformly random decomposition is compared, through relative entropy, with the one obtained by removing random Hamilton cycles one after another. The main new step is a second moment computation for decompositions of regular graphs of slowly growing degree, where two families of cycles have to be Hamiltonian simultaneously. The asymptotic formula has been verified, without any hypothesis, in the proof assistant Lean~4; not every statement of the text has been.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The result}
The edges of the complete graph on $N=2n+1$ vertices can be partitioned into $n$ Hamilton cycles; Walecki's zigzag construction, recalled in Section~\ref{sec:entropy}, does it. We ask in how many ways. The vertices are labelled, the cycles are unoriented and numbered $1,\dots,n$; let $\Col(K_N)$ be the number of such \emph{ordered Hamiltonian decompositions}. The number of decompositions without an order on the cycles is $\Col(K_N)/n!$.

\begin{maintheorem}\label{thm:main}
As $n\to\infty$, with $N=2n+1$,
\begin{equation}\label{eq:main}
 \Col(K_N)\sim\e^{-5/12}\,\bigl((2n)!\bigr)^{n}\Bigl(\frac{n!}{n^n}\Bigr)^{N}.
\end{equation}
\end{maintheorem}

Theorem~\ref{thm:main} is verified in Lean~4 with the library Mathlib, without any hypothesis. Neither Corollary~\ref{cor:ratio} nor each lemma of this text is; Section~\ref{sec:formal} says precisely what has been checked.

No rate of convergence and no explicit range of $n$ is claimed. Note that $(2n)!=2\pmk$, where $\pmk=(N-1)!/2$ is the number of Hamilton cycles of $K_N$; so \eqref{eq:main} has the same shape, with the same constant $\e^{-5/12}$, as the formula $\e^{-5/12}(2\jj)^n(n!/n^n)^N$ for the number of $2$-factorizations of $K_N$, $\jj$ being the number of $2$-factors, proved in the companion article \TF{Theorem~A}. Comparing the two formulas gives the following.

\begin{maincorollary}\label{cor:ratio}
A uniformly random ordered $2$-factorization of $K_{2n+1}$ is a Hamiltonian decomposition with probability
\[
 (1+o(1))\,\e^{5/16}\Bigl(\frac{\e^{3/4}\sqrt\pi}{2\sqrt N}\Bigr)^{n}.
\]
\end{maincorollary}
\begin{proof}
By \TF{(3.2)}, $\jj=N!\,\e^{-3/4}(\pi N)^{-1/2}\bigl(1-\frac5{8N}+O(N^{-2})\bigr)$. Hence $\pmk/\jj=q\,(1+\frac5{8N}+O(N^{-2}))$ with $q=\e^{3/4}\sqrt\pi/(2\sqrt N)$, and $(\pmk/\jj)^n\sim\e^{5/16}q^n$. Divide \eqref{eq:main} by the formula of \TF{Theorem~A}.
\end{proof}

\subsection{Small cases}
Table~\ref{tab:values} compares the exact numbers with the right side of \eqref{eq:main}. The unordered numbers $\Col(K_N)/n!$ are sequence A175554 of \cite{OEIS}, whose last term is due to Mutoh \cite{Mutoh}; we recomputed the values of the table by computer. They check conventions and constants, but say nothing about the rate of convergence.

\begin{table}[ht]
\centering
\begin{tabular}{r r r c}
\toprule
$N$ & $\Col(K_N)$ & right side of \eqref{eq:main} & quotient\\
\midrule
3 & 1 & 1.318 & 0.7584\\
5 & 12 & 11.87 & 1.0113\\
7 & 5760 & 6584.97 & 0.8747\\
9 & 960906240 & $9.7469\cdot10^{8}$ & 0.9859\\
11 & 108683652936499200 & $1.11046\cdot10^{17}$ & 0.9787\\
\bottomrule
\end{tabular}
\medskip
\caption{Exact numbers of ordered Hamiltonian decompositions of $K_N$.}\label{tab:values}
\end{table}

\subsection{Earlier and simultaneous work}
Glebov, Luria and Sudakov \cite{GLS} proved that $K_N$ has $N^{(1+o(1))N^2/2}$ Hamiltonian decompositions, which determines the logarithm of their number to first order; for regular oriented graphs see Ferber, Long and Sudakov \cite{FLS}. For general (not necessarily Hamiltonian) factors, Lee \cite{Lee} obtained the exponential order of the number of $2$-factorizations of dense regular graphs, and Hasheminezhad and McKay \cite{HM} conjectured a formula for partitions of $K_N$ into a small number of regular factors. To our knowledge no equivalent of $\Col(K_N)$ had been proved; this statement rests on searches of arXiv, of several repositories and of works citing the main references, which cannot be exhaustive.

Several ingredients of the present proof are close to known results.
\begin{itemize}
\item Let $M_1,M_2$ be two perfect matchings on $2k$ points with $c$ common edges, let $G$ be a random one, and let $R$ be the probability that both $M_1\cup G$ and $M_2\cup G$ are Hamilton cycles, divided by the value which independence would give (Section~\ref{sec:matchings}). Much is known about $R$. Kim and Wormald \cite{KW} studied random matchings which induce Hamilton cycles; we have seen the abstract of \cite{KW} but not its full text. As quoted by Laeder \cite[in a draft which is not peer reviewed]{Laeder}, their Theorem~4 gives $R=1+O((1+c)/k)$ when $M_1\cup M_2$ has at most $k/40$ cycles, a common edge counting as a cycle. For such pairs neither the limit nor the order of the error term is new. Theorem~\ref{thm:H} gives the same bound, for $c\le k/2$, without restriction on the number of cycles; as far as we know, this is what it adds. For disjoint matchings the limit, uniformly over all pairs, was also announced by He \cite{He}, of whose manuscript we have only seen the abstract. Laeder \cite{Laeder} states explicit upper bounds for $R$, with proofs, in his unreviewed draft. See also Glock and Sgueglia \cite{GS}.

In the proof of Theorem~\ref{thm:main} the pairs $M_1,M_2$ are what remains of a row and of a column of cycles, and as written it applies Theorem~\ref{thm:H} to all of them, without any information on their number of cycles. We have not examined whether the case of at most $k/40$ cycles, covered by the quoted theorem, would suffice for this proof. In any case, what we claim for Theorem~\ref{thm:H} is only that, as far as we know, its bound for $c\le k/2$ had not been obtained without a condition on the number of cycles.
\item Ferber, Haenni and Jain \cite{FHJ} determined the probability that a slowly growing number of random Hamilton cycles of $K_N$ are edge-disjoint; see also \cite[Corollary~3.5]{HM}.
\item H.~Lyu, in a research draft dated 22 December 2026 \cite{Lyu}, not yet peer reviewed, proves that for every sequence of degrees $3\le d\le m-1$ with $md$ even, a random $d$-regular graph on $m$ vertices has with high probability a Hamiltonian decomposition (with an additional perfect matching if $d$ is odd). He obtains the bound $O((mpq)^{-3})$, with $p=r/(m-1)$ and $q=1-p$, for the relative variance of the number of Hamilton cycles of a random $r$-regular graph, uniformly for $mr$ even and $\min(r,m-1-r)\ge r_0$, where $r_0$ is an absolute constant, and he compares the degrees $d$ and $d-2$ by removing a Hamilton cycle. His draft also contains the proportion $\exp(-b'+O(b'^2/m))$ of Hamilton cycles of $K_m$ which avoid a given $b'$-regular graph, $b'=o(m)$ \cite[Proposition~8.3]{Lyu}; this is the case of regular graphs of our formula \eqref{eq:avoid} and of Lemma~\ref{lem:nearcomplete}. This work is independent of ours and was made public while ours was being completed. Consequently the concentration of the number of Hamilton cycles which we use (Proposition~\ref{prop:conc}) is not presented as new: up to degrees of order $m/2$ Lyu's variance bound gives the same order as ours, and near the complete graph, where his theorem is weaker than our bound, his draft treats the complementary degrees separately. The subject of \cite{Lyu} is existence in random regular graphs, and we found in it no enumeration of the decompositions of $K_N$.
\end{itemize}
For the number of Hamilton cycles as a permanent-like quantity, the Gaussian representation used in Section~\ref{sec:zerofree} is related to the technique of Divoux and Wang \cite{DW}.

\subsection{Relation with the companion articles}
The method is that of our article \cite{OF} on one-factorizations, whose overall plan for the upper bound follows ideas of Mira \cite{Mira}, and of the companion article \cite{TF} on $2$-factorizations (\TFdoi). A Hamiltonian decomposition is a $2$-factorization, so several statements of \cite{TF} apply without change; Section~\ref{ss:borrowed} lists them. The reader needs \cite{TF} at hand.

\subsection{Idea of the proof}
Remove from $K_N$ a random Hamilton cycle, then another one from what remains, and so on. If the number of Hamilton cycles of the graph remaining after each step were close to its average over regular graphs of that degree, $\Col(K_N)$ would be close to the product of these averages. Three facts make this rigorous: concentration of the number of Hamilton cycles for degrees which tend to infinity; a comparison of logarithms which controls the structured graphs arising from uniformly random decompositions; and the fact that the number of decompositions of a random $2k$-regular graph, $k\to\infty$ slowly, is close to its mean. The last one is where Hamiltonicity is delicate. A pair of decompositions $(C_i)$, $(C'_j)$ of one graph is encoded by the $k^2$ sets of edges $C_i\cap C'_j$, each modelled by a random matching of half-edges. We have to evaluate the probability that all the $C_i$ \emph{and} all the $C'_j$ are Hamiltonian. It factorises asymptotically: each cycle contributes a factor computed from Eulerian circuits (Section~\ref{sec:rows}); rows and columns decouple, by the analysis of two matchings and a random one (Sections~\ref{sec:matchings} and~\ref{sec:decoupling}); and the condition that the graph be simple has, given Hamiltonicity, almost the same probability as for $2$-factors (Section~\ref{sec:collisions}).

\section{Notation and plan of the proof}\label{sec:overview}

\subsection{Notation}
The notation is that of \cite{TF}. All graphs are simple and labelled on $[N]$, unless multigraphs are mentioned, and
\[
 N=2n+1,\qquad d=N-1=2n,\qquad b=\lfloor N^{1/200}\rfloor .
\]
The letter $j$ denotes half a degree: a graph of degree $2j$ has density $p=j/n$. We write $\mu_r$ for the uniform law on $r$-regular graphs on $[N]$, $\E_r$ for its expectation and $\Nr_r$ for the number of these graphs. The colours are now \emph{Hamilton cycles}: for a $2j$-regular graph $G$ let $Z(G)$ be the number of Hamilton cycles of $G$ and $\Col(G)$ the number of its ordered Hamiltonian decompositions. Put $\pmk=Z(K_N)=(N-1)!/2$ and
\[
 z_{2j}=\E_{2j}Z,\qquad P_j=\prod_{i=1}^jz_{2i},\qquad f_j(G)=\Col(G)/P_j .
\]
(Walecki's construction and relabelling show $z_{2j}>0$ for $j\ge1$.) The number of $2$-factors of $K_N$ is denoted by $\jj$. All $O(\cdot)$ and $o(\cdot)$ refer to $N\to\infty$.

\subsection{Plan}
Let $\Qlaw$ be the law of the construction which removes from $K_N$ a uniformly random Hamilton cycle, then a random Hamilton cycle of what remains, and so on; let $G_j$ be the graph of degree $2j$ left after $n-j$ steps. Section~\ref{sec:counting} contains elementary counting. Sections~\ref{sec:zerofree} and~\ref{sec:concentration} give the concentration of $Z$ through a polynomial without zeros on a large disc. Sections~\ref{sec:block}--\ref{sec:collisions} prove that $f_k$ is close to $1$ in mean square when $k\to\infty$, $k\le2b$. Section~\ref{sec:entropy} deduces $\Col(K_N)\sim P_n$, and Section~\ref{sec:evaluation} evaluates $P_n$.

\subsection{What is taken from the two articles}\label{ss:borrowed}
Numbers of the form ``\TF{4.1}'' refer to the companion article, those of the form ``\OF{7.6}'' to \cite{OF}. The notation is as above: $G$ has the law $\mu_r$, $p=r/(N-1)$, $p_*=\min(p,1-p)$, $r_*=\min(r,N-1-r)$, and $a_e=\ind_{\{e\in G\}}-p$.

\emph{Statements used as they stand.}
\begin{enumerate}
\item \TF{Theorem~A}: the number of ordered $2$-factorizations of $K_N$ is $(1+o(1))\e^{-5/12}(2\jj)^n(n!/n^n)^N$ (used for Corollary~\ref{cor:ratio}).
\item \TF{(3.2)}: $\jj=N!\,\e^{-3/4}(\pi N)^{-1/2}(1-\frac5{8N}+O(N^{-2}))$.
\item \TF{Proposition~4.1}, for any $N$ and $1\le r\le N-2$ with $Nr$ even: (1) for a set $S$ of boundedly many edges, $|\E\prod_{S}a_e|\le Cp_*^{|S|}r_*^{-\lceil|S|/2\rceil}$; (2) $\mu_r(S\subset G)\le(8p)^{|S|}$ if $|S|\le N/16$; (3) with $V$ the adjacency matrix minus $p(\mathbf J-I)$, $\mu_r(\|V\|_{\op}>s)\le2\cdot9^NN^{N+2}\e^{-s^2/4}$; (4) a product of boundedly many $a_e$ with $m$ distinct edges, $u$ of them occurring once, has mean $O(p_*^mr_*^{-\lceil u/2\rceil})$; (5) for a fixed graph $F$ with $e$ edges and $\iota$ pairs of adjacent edges, $\mu_r(F\subset G)=p^e\{1-\iota(\frac1r-\frac1{N-1})+O(r^{-2})\}$; (6) if $F$ has $v$ vertices, $e$ edges, $\chi$ components, $v+1\le e+\chi$, and $|c|\le C_0N^{1-\chi}r^{-e}$, then $\Var(c\,\inj(F,G))=O(r^{-3})$.
\item \TF{Lemma~4.2}: for fixed $s>0$ and $K$, uniformly for $b/2\le j\le n$, $\mu_{2j}(\|B_G\|_{\op}>sj^{-1/3})=O(N^{-K})$, and the same holds for the union of $j$ random colours of any ordered $2$-factorization of $K_N$. Here $B_G=Y_G/N$, with $Y_G$ as in Section~\ref{sec:zerofree}.
\item \OF{(7.3)}: a centred complex Gaussian vector with covariance $\Sigma$, $\|\Sigma\|_{\op}\le\delta$, can be realised as $X_1+\mathrm iX_2$, the density of $(X_1,X_2)$ being in dimension $v$ at most $3^v$ times that of independent real Gaussians of variance $3\delta/2$.
\item \OF{(7.6)}: for $\xi$ centred Gaussian with covariance $\Gamma$ and entire functions $g_a$ of growth $\e^{C|w|^2}$ (with $\|\Gamma\|_{\op}$ small), the joint cumulant of the $g_a(\xi_a)$, $a\in S$, is the sum over the trees $\vartheta$ on $S$ of $\prod_{ac\in\vartheta}\Gamma_{ac}$ times the integral over $[0,1]^{|S|-1}$ of the mean, for an interpolated covariance $(\Gamma_{ac}\Theta_{ac})$, of the product of the derivatives of the $g_a$ of orders $\deg_\vartheta a$; $\Theta_{ac}$ is the minimum of the parameters on the path from $a$ to $c$. The extension to units made of several sites is in the proof of \TF{Lemma~5.2}.
\item \OF{(9.4)}: if $F$ has $v$ vertices, $e$ edges, $\chi$ components and $v+1\le e+\chi$, and $R$ is a bounded set of edges, then $\sum_\varphi N^{-|\varphi F\setminus R|}=O(N^{\chi-1})$, over the injective maps $\varphi\colon V(F)\to[N]$.
\item \TF{Lemma~8.3}: for the Gaussian integral $I_k$ of \eqref{eq:sumsq}, uniformly for $3\le k\le 2b$,
\[
 I_k\sim\Bigl(\frac{(2k)!}{2^{2k}}\Bigr)^{N}\Bigl(\frac{2N}{\e k}\Bigr)^{Nk}2^{k-\frac12}\Bigl(\frac{2k-2}{2k-1}\Bigr)^{-(k-1)^2/2},
\]
and the profiles which are not typical in the sense of \eqref{eq:typical} carry at most a proportion $\exp(-N^{1/10})$ of $I_k$.
\item \TF{Table~2}: the expansion, for a matrix $Y$ with zero diagonal and vanishing row sums, of the sums of $\prod_{e\in S}Y_e$ over the copies of a small graph; the rows used are reproduced in Section~\ref{sec:evaluation}.
\end{enumerate}

\emph{Arguments adapted from the two articles, with the substitutions made in the text.}
\begin{itemize}
\item \TF{Lemmas~5.1, 5.2}: the passage from a zero-free disc to the expansion of the logarithm, and the way of organising the cluster expansion (Section~\ref{sec:zerofree}).
\item \TF{Lemmas~6.3, 6.4}: cumulants and shapes; proved again here in the case needed (Lemmas~\ref{lem:cumulant} and~\ref{lem:templates}). \TF{Lemma~6.5}: from the conclusion of Lemma~\ref{lem:templates} to the statement of Lemma~\ref{lem:shape}.
\item \TF{Proposition~7.1, Lemma~7.2}: concentration (Proposition~\ref{prop:conc}).
\item \TF{Proposition~9.1}: comparison of logarithms (Proposition~\ref{prop:comp}); \TF{Section~10}: entropy (Section~\ref{sec:entropy}).
\item \TF{Lemma~11.1}: the dense expansion, and the evaluation of the product (Section~\ref{sec:evaluation}).
\item The proof of \OF{Lemma~10.3}, stated there for $b$-regular graphs and even $N$: for two $2b$-regular graphs $H,H'$ on $[N]$ and a uniform permutation $\sigma$, \[\PP(\sigma H'\text{ and }H\text{ have no common edge})=(1+o(1))\,\e^{-2b^2},\] uniformly (Proposition~\ref{prop:two}).
\item The final computation of \TF{Section~8}, for $k\to\infty$, $k\le2b$, which gives $\Nr_{2k}I_k\exp(-k^2+\frac k4+\frac1{16})=(1+o(1))(C_k^{(2)})^2$, where $C_k^{(2)}$ is the number of ordered $k$-tuples of disjoint $2$-factors of $K_N$ (Proposition~\ref{prop:block}).
\end{itemize}

\section{Elementary counting}\label{sec:counting}

\subsection{Hamilton cycles containing a given forest}
A \emph{linear forest} is a graph whose components are paths. For a linear forest $S$ on $[N]$ let $P(S)$ be the number of its paths with at least one edge.

\begin{lemma}\label{lem:forest}
Let $S$ be a linear forest with $k\le N-1$ edges and $N\ge3$. The number of Hamilton cycles of $K_N$ containing $S$ is $2^{P(S)-1}(N-k-1)!$. Hence, for a uniform Hamilton cycle $C$ of $K_N$,
\begin{equation}\label{eq:forest}
 \PP(S\subset C)=2^{P(S)}\frac{(N-k-1)!}{(N-1)!}.
\end{equation}
\end{lemma}
\begin{proof}
Regard each path of $S$ as one object. There are $N-k$ objects, $P=P(S)$ of which can be traversed in two ways. A cyclic arrangement of the objects with chosen traversals is an oriented Hamilton cycle containing $S$; there are $(N-k-1)!\,2^{P}$ of them. If $N-k\ge3$, or if $N-k\le2$ and $P\ge1$, reversing the orientation is a free involution on them (the cases $N-k\le2$ are checked directly), and we obtain $2^{P-1}(N-k-1)!$. If $P=0$ then $k=0$.
\end{proof}

\begin{lemma}\label{lem:allsizes}
For all large $N$, a uniform Hamilton cycle $C$ of $K_N$ and every set $S$ of edges, $\PP(S\subset C)\le(6/N)^{|S|}$.
\end{lemma}
\begin{proof}
Let $k=|S|$; the probability is zero unless $S$ is a linear forest or a Hamilton cycle. In the second case it is $1/\pmk\le(6/N)^N$. In the first, $P(S)\le k$ and $(N-1-k)!/(N-1)!\le(\e/(N-1))^k$, so \eqref{eq:forest} is at most $(2\e/(N-1))^k$, and $2\e<6$.
\end{proof}

\subsection{Exchanges}
\begin{lemma}\label{lem:edge}
\begin{enumerate}
\item Let $H$ be a $D$-regular graph on $[N]$ with $D\ge3N/4$, let $S$ be a set of a bounded number of edges and $N$ large. A uniform Hamilton cycle $C$ of $H$ satisfies $\PP(S\subset C)\le(8/N)^{|S|}$.
\item Let $A$ be a graph of maximum degree at most $l=o(N)$. A uniform Hamilton cycle $C$ of $K_N$ avoiding $A$ contains a given edge $xy\notin A$ with probability $\frac2N\bigl(1+O(\frac{l+1}N)\bigr)$, and it contains a given bounded set of $k$ edges with probability $O(N^{-k})$.
\end{enumerate}
\end{lemma}
\begin{proof}
Both graphs have a Hamilton cycle by Dirac's theorem. Let $H$ be $D$-regular, or $H$ the complement of $A$. Let $xy\notin S$, and let $C\supset S\cup\{xy\}$ be oriented so that $x$ precedes $y$. Choose an edge $uv$ of $C$, oriented in the same sense, with $u,v$ not ends of edges of $S\cup\{xy\}$, such that $ux,vy$ are edges of $H$ not in $C$. Removing $xy,uv$ from $C$ leaves a path from $y$ to $u$ and a path from $v$ to $x$; adding $xu,yv$ gives again a single cycle $C'$, which contains $S$ and not $xy$. Conversely, given $C'$, the vertex $u$ is one of the two neighbours of $x$ and $v$ one of the two neighbours of $y$, and exactly two of these four choices give a single cycle after the reverse exchange. So each $C'$ arises at most twice. The number of admissible $uv$ is at least $2D-N-O(1)\ge N/4$ in case (1), and at least $N-O(l+1)$ in case (2). Hence
\[
 \PP(S\cup\{xy\}\subset C)\le\frac{2}{\#\{\text{admissible }uv\}}\,\PP(S\subset C).
\]
This gives (1), and the upper bounds in (2).

For the lower bound in (2), let $C'$ be a cycle avoiding $A$ with $xy\notin C'$, and orient it. Take for $(u,v)$ the two successors of $x$ and $y$, or the two predecessors; then $u\ne v$, and replacing $xu,yv$ by $xy,uv$ gives a Hamilton cycle containing $xy$, which is allowed unless $uv\in A$ or $uv\in C'$. By the upper bound just proved, a given set of two edges lies in $C'$ with probability $O(N^{-2})$, and of three edges with probability $O(N^{-3})$. Hence the expected numbers of excluded pairs are $O(Nl\cdot N^{-2})$ and $O(N^2\cdot N^{-3})$. A cycle $C\ni xy$ arises at most $N$ times (choose $uv$). Therefore $2\bigl(1-O(\frac{l+1}N)\bigr)\PP(xy\notin C)\le N\,\PP(xy\in C)$, and $\PP(xy\notin C)=1-O(1/N)$.
\end{proof}

Excluding edges one at a time gives (for regular $A$ see also \cite{Lyu}): if $A$ has $m_0$ edges and maximum degree at most $l=o(N)$, then a uniform Hamilton cycle of $K_N$ avoids $A$ with probability
\begin{equation}\label{eq:avoid}
 \exp\Bigl(-\frac{2m_0}N+O\Bigl(\frac{m_0(l+1)}{N^2}\Bigr)\Bigr).
\end{equation}

\subsection{Very dense graphs, incidences, small degrees}
\begin{lemma}\label{lem:nearcomplete}
Uniformly for $0\le\jc\le N^{1/4}$ and $j=n-\jc$, every $2j$-regular graph $G$ satisfies $Z(G)=\pmk\exp(-2\jc+O(\jc^{\,2}/N))$, hence $|Z(G)/z_{2j}-1|\le C\jc^{\,2}/N$.
\end{lemma}
\begin{proof}
Apply \eqref{eq:avoid} to the complement of $G$, which has degree $2\jc$; the mean $z_{2j}$ then has the same form.
\end{proof}

The map $(G,F)\mapsto(G\setminus F,F)$ is a bijection from the pairs formed by a $2j$-regular graph $G$ and a Hamilton cycle $F$ of $G$ to the pairs formed by a $(2j-2)$-regular graph $G'$ and a Hamilton cycle $F$ of its complement, which has degree $2n-2j+2$. Hence, as in \TF{(3.3)},
\begin{equation}\label{eq:inc}
 \Nr_{2j}z_{2j}=\Nr_{2j-2}z_{2n-2j+2},\qquad\text{so}\qquad\Nr_{2k}P_k=\prod_{i=1}^kz_{2n-2i+2}.
\end{equation}
Let $C_k=\sum_G\Col(G)$, over $2k$-regular $G$: the number of ordered $k$-tuples of disjoint Hamilton cycles of $K_N$.

\begin{lemma}\label{lem:smallcounts}
Uniformly for $1\le k\le2b$,
\begin{equation}\label{eq:ck}
 C_k=\pmk^k\exp\bigl(-k(k-1)+O(k^3/N)\bigr),\qquad\Nr_{2k}P_k=C_k(1+o(1)).
\end{equation}
Consequently the random construction gives to each ordered $k$-tuple of disjoint Hamilton cycles the probability $(1+O(k^3/N))/C_k$.
\end{lemma}
\begin{proof}
When $i$ disjoint cycles have been chosen, the next one avoids a $2i$-regular graph with $Ni$ edges; by \eqref{eq:avoid} there are $\pmk\exp(-2i+O(i^2/N))$ choices. Multiply over $i<k$. By \eqref{eq:inc} and Lemma~\ref{lem:nearcomplete}, $\Nr_{2k}P_k=\prod_{i<k}\pmk\exp(-2i+O(i^2/N))$.
\end{proof}

\section{A polynomial and its zero-free disc}\label{sec:zerofree}

\subsection{Statement}
Let $H$ be $2j$-regular, let $Y$ be the matrix with zero diagonal and $Y_{xy}=\ind_{\{xy\in H\}}/p-1$ $(x\ne y)$, where $p=j/n$, and $B=Y/N$. The row sums of $Y$ vanish. For a uniform Hamilton cycle $F$ of $K_N$ put
\[
 W_H(t)=\E_F\prod_{e\in F}(1+tY_e),
\]
a polynomial of degree at most $N$ with $W_H(0)=1$ and
\begin{equation}\label{eq:W1}
 W_H(1)=Z(H)/(\pmk p^N).
\end{equation}

\begin{lemma}\label{lem:zero}
Let $\eta=10^{-5}$, $j\ge b$ and $\|B\|_{\op}\le2j^{-1/3}$. For all large $N$, $W_H$ has no zero in $|t|\le j^\eta$. Consequently, if $\ell_0$ is fixed with $\eta(\ell_0+1)\ge1200$,
\begin{equation}\label{eq:finite}
 \log W_H(1)=\sum_{i=1}^{\ell_0}[t^i]\log W_H(t)+O(N^{-4})
\end{equation}
(logarithm vanishing at $t=0$).
\end{lemma}
The second statement follows from the first, as in \TF{Lemma~5.1}: factor $W_H$ over at most $N$ zeros of modulus larger than $R=j^\eta$; the terms of order $>\ell_0$ add up to $O(NR^{-\ell_0-1})$, and $R^{\ell_0+1}\ge b^{1200}$. The rest of the section proves the first statement.

\subsection{Linear forests and determinants}
Define
\[
 L(z)=\sum_{S}2^{P(S)}\prod_{e\in S}zB_e,
\]
the sum over the linear forests $S$ of $K_N$; it has degree at most $N-1$. Separating in $\prod_{e\in F}(1+tY_e)$ the term which uses all $N$ edges, and using Lemma~\ref{lem:forest}, we get
\begin{equation}\label{eq:WL}
 W_H(t)=\sum_{k<N}\bigl([z^k]L\bigr)(tN)^k\frac{(N-1-k)!}{(N-1)!}+R(t),\qquad R(t)=\frac{t^N}{\pmk}\sum_{F}\prod_{e\in F}Y_e .
\end{equation}

In the rest of the section, $\Omega=zB$, a symmetric matrix with zero diagonal and vanishing row sums, and $\Omega_R$ is its principal submatrix on $R\subset[N]$. A \emph{partial injection} of $T\subset[N]$ is a set $E$ of arcs $u\to v$, $u,v\in T$, $u\ne v$, such that no vertex is the origin of two arcs or the end of two arcs; put $\Pi(T)=\sum_E\prod_{u\to v\in E}\Omega_{uv}$.

\begin{lemma}\label{lem:PI}
$L(z)=\sum_{R\subset[N]}\det(-\Omega_R)\,\Pi([N]\setminus R)$.
\end{lemma}
\begin{proof}
In $\det(-\Omega_R)=\sum_{\sigma}\mathrm{sgn}\,\sigma\,(-1)^{|R|}\prod_{v\in R}\Omega_{v\sigma v}$ only permutations without fixed point occur, and $\mathrm{sgn}\,\sigma\,(-1)^{|R|}=(-1)^{c(\sigma)}$, where $c$ is the number of cycles. So a term of the right side is a partial injection $E$ of $[N]$, obtained as the union of the graph of $\sigma$ and a partial injection of the complement, together with the choice of the set of cycles of $E$ which belong to $\sigma$; it carries the sign $(-1)^{\#\text{chosen cycles}}$. Summing over the choice leaves the $E$ without directed cycle (cycles of length two included). These are the orientations of linear forests in which each path is directed from one end to the other, $2^{P(S)}$ for each $S$.
\end{proof}

For a complex symmetric matrix $\Sigma$ let $\E_\Sigma$ be the Gaussian expectation with covariance $\Sigma$ (Wick's formula). Consider variables $w=(\alpha_v,\beta_v)_{v\in[N]}$ with covariance
\[
 W=\begin{pmatrix}0&\Omega\\\Omega&0\end{pmatrix}.
\]
Expanding the product and applying Wick's formula, $\E_W\prod_{v\in T}(1+\alpha_v)(1+\beta_v)=\Pi(T)$: a pairing matches the chosen $\alpha_u$ with the chosen $\beta_v$ bijectively, with weight $\Omega_{uv}$, and the diagonal vanishes.

\begin{lemma}\label{lem:rep}
Suppose $\|\Omega\|_{\op}$ small, and let $K=\Omega(I-\Omega)^{-1}$, $\Gamma=W(I+W)^{-1}$,
\[
 h(x)=\e^{-x+x^2/2},\quad u(x)=(1+x)h(x),\quad u_v=u(\alpha_v)u(\beta_v),\quad\gamma_v=u_v-h(\alpha_v)h(\beta_v).
\]
Then $L(z)=\det(I-\Omega)\det(I-\Omega^2)^{-1/2}\,X([N])$, where
\begin{equation}\label{eq:X}
 X(S)=\sum_{Q\subset S}\det K_Q\;\E_\Gamma\Bigl[\prod_{v\in Q}\gamma_v\prod_{v\in S\setminus Q}u_v\Bigr].
\end{equation}
\end{lemma}
\begin{proof}
Since $I+K=(I-\Omega)^{-1}$, the determinant of $K+\mathrm{diag}(\ind_{[N]\setminus R})=(I-\Omega)^{-1}\bigl(I-(I-\Omega)\,\mathrm{diag}(\ind_R)\bigr)$ equals $\det\Omega_R/\det(I-\Omega)$. Expanding it along the diagonal entries gives
\[
 \det\Omega_R=\det(I-\Omega)\sum_{Q\supset R}\det K_Q .
\]
Insert this in Lemma~\ref{lem:PI} and exchange the sums; with $p_v=(1+\alpha_v)(1+\beta_v)$,
\[
 L(z)=\det(I-\Omega)\sum_{Q}\det K_Q\,\E_W\sum_{R\subset Q}(-1)^{|R|}\prod_{v\notin R}p_v=\det(I-\Omega)\sum_Q\det K_Q\,\E_W\Bigl[\prod_{Q}(p_v-1)\prod_{Q^c}p_v\Bigr].
\]
The row sums of $W$ vanish, so $\sum_v(\alpha_v+\beta_v)$ has zero covariance with all the variables, and the factor $\exp(-\sum_v(\alpha_v+\beta_v))$ may be inserted in $\E_W$. Now $(p_v-1)\,\e^{-\alpha_v-\beta_v}=\gamma_v\e^{-(\alpha_v^2+\beta_v^2)/2}$ and $p_v\,\e^{-\alpha_v-\beta_v}=u_v\e^{-(\alpha_v^2+\beta_v^2)/2}$. Finally $\E_W[f\e^{-|w|^2/2}]=\det(I+W)^{-1/2}\E_\Gamma f$ (complete the square for real positive definite covariances of small norm, and continue analytically in the covariance), and $\det(I+W)=\det(I-\Omega^2)$.
\end{proof}

\subsection{Cluster expansion}
\begin{lemma}\label{lem:cluster}
Uniformly for $|z|\le j^{2\eta}$, under the hypotheses of Lemma~\ref{lem:zero}, $L(z)=\e^{\Phi(z)}$ with $\Phi$ analytic and $\Phi(z)=o(N)$.
\end{lemma}
\begin{proof}
\emph{Covariances.} $\|\Omega\|_{\op}\le2j^{2\eta-1/3}$, so $\|K\|_{\op},\|\Gamma\|_{\op}\le\delta:=4j^{2\eta-1/3}$. The absolute row sums of $B$ are at most $2$, so those of $\Omega$ and $W$ are at most $2j^{2\eta}$. Expanding $K$ and $\Gamma$ in powers of $\Omega$ and $W$, using the row sums for the first $1000$ powers and, for the tail, that an absolute row sum is at most $\sqrt{2N}$ times the operator norm (recall $N<(j+1)^{200}$), we obtain that the absolute row sums of $K$ and $\Gamma$ are at most $L_1:=j^{1/20}$.

\emph{Polymers.} We have $\det K_Q=\sum_{\sigma}\prod_{c}\kappa_c$, the product over the cycles $c=(a_1\dots a_\lambda)$ of the permutation $\sigma$ of $Q$, where $\kappa_c=(-1)^{\lambda-1}K_{a_1a_2}K_{a_2a_3}\cdots K_{a_\lambda a_1}$. So $X(S)$ is a sum over families $M$ of disjoint cycles in $S$. Call \emph{units} the cycles of $M$ and the single sites outside them; the function of a cycle is $\prod_{a\in c}\gamma_a$, that of a single site $a$ is $u_a$. Expanding the expectation into joint cumulants of the functions of the units, and collecting the sites of the units of one cumulant into one set, we get
\[
 X(S)=\sum_{\{P_1,\dots,P_m\}\text{ partition of }S}\ \prod_iz(P_i),
\]
where $z(P)$ is the sum over the unit structures $M$ on $P$ of $\prod_{c\in M}\kappa_c$ times the joint cumulant of all the units. Write $z(P)=\ind_{\{|P|=1\}}+\omega(P)$.

\emph{Interpolation.} We use the forest interpolation formula \OF{(7.6)} with units in place of sites, as in \TF{Lemma~5.2}: the joint cumulant is a sum over trees $\vartheta$ on the set of units, each edge of $\vartheta$ being attached to one of the two variables at a site of each of the two units which it joins and carrying the corresponding entry of $\Gamma$, of integrals over $[0,1]^{|\vartheta|}$ of expectations with an interpolated covariance $\Sigma$, $\|\Sigma\|_{\op}\le\delta$, of the product of the functions, differentiated as prescribed by $\vartheta$. Let $d_a$ be the number of edges of $\vartheta$ at site $a$. The functions $u$, $h$ are entire of growth $\e^{C|x|^2}$; moreover $u_a-1$ vanishes to order three and $\gamma_a$ to order one at the origin of $\mathbb C^2$. By Cauchy's estimate, a derivative of total order $d_a$ of $\gamma_a$ is at most $C^{d_a+1}\sqrt{d_a!}\,|w_a|^{\max(1-d_a,0)}\e^{C|w_a|^2}$, and of $u_a$, for $d_a\ge1$, at most $C^{d_a+1}\sqrt{d_a!}\,|w_a|^{\max(3-d_a,0)}\e^{C|w_a|^2}$. With the realisation and density bound of \OF{(7.3)}, the integral is at most $C^{v}\delta^{e/2}\prod_a\sqrt{d_a!}$, where $v=|P|$ and $e$ is the sum of $\max(3-d_a,0)$ over single sites and $\max(1-d_a,0)$ over sites of cycles (the single unit with $v=1$ is treated below).

\emph{Power of $\delta$.} Let $v\ge2$, with $n_1$ single sites and $m$ cycles. Then $\vartheta$ has $n_1+m-1$ edges, so $\sum_ad_a=2(n_1+m-1)$ and
\[
 e\ge 3n_1+(v-n_1)-2(n_1+m-1)=v+2-2m .
\]
In each cycle bound one factor $|K_{a_\lambda a_1}|$ by $\delta$. Since $e\ge0$ and $e\ge v+2-2m$, the total power of $\delta$ is at least $m+e/2\ge v/2+1$.

\emph{Summation.} The edges of $\vartheta$, together with the edges of each cycle except the one just bounded, form a tree $\tau$ on $P$. Sum over the sets $P$ containing a given site by placing the other sites successively along $\tau$, dropping distinctness: each of the $v-1$ edges costs at most $L_1$ (a row sum of $|K|$ or $|\Gamma|$), and we divide by $(v-1)!$ for the labelling. A labelled tree comes from at most $C^v$ choices of which edges and sites belong to cycles, of the orientations of the cycles and of the variables, and $d_a\le\deg_\tau a$. By Cayley's formula with prescribed degrees, $\sum_\tau\prod_a\sqrt{(\deg_\tau a)!}\le(v-1)!\,C^v$. Hence
\[
 \sum_{P\ni a,\,|P|=v}|\omega(P)|\le C^v\delta^{v/2+1}L_1^{v-1}\le C^vj^{-v/10},
\]
because $\delta^{1/2}L_1\le 2j^{\eta-1/6+1/20}$ and $\delta^{3/2}\le j^{-1/10}$. For $v=1$, $\omega(\{a\})=\E_\Gamma u_a-1+K_{aa}\E_\Gamma\gamma_a=O(\delta^{3/2})$.

\emph{Conclusion.} $X(S)=X(S\setminus\{a\})+\sum_{a\in P\subset S}\omega(P)X(S\setminus P)$, and $\sum_{P\ni a}|\omega(P)|2^{|P|}=o(1)$. By induction on $|S|$, $X(S)\ne0$, $X(S)/X(S\setminus\{a\})=1+o(1)$ and $|X(S\setminus\{c\})/X(S)|\le2$. So $\log X([N])=o(N)$ with an analytic branch. The two determinants in Lemma~\ref{lem:rep} also have logarithms $o(N)$.
\end{proof}

\subsection{The Gamma integral}
\begin{proof}[Proof of Lemma~\ref{lem:zero}]
If $X$ has the Gamma law with shape $N$ and rate $N$, then $\E X^{-k}=N^k(N-k-1)!/(N-1)!$ for $k<N$. Hence by \eqref{eq:WL}
\begin{equation}\label{eq:gamma}
 W_H(t)=\frac{N^N}{(N-1)!}\int_0^\infty L(t/x)\,x^{N-1}\e^{-Nx}\dif x+R(t).
\end{equation}
\emph{The remainder.} Let $M=tY$. A Hamilton cycle corresponds to $2N$ cyclic enumerations of $[N]$. By inclusion--exclusion, the sum of $\prod_iM_{\sigma_i\sigma_{i+1}}$ over all cyclic enumerations $\sigma$ equals $\sum_{U\subset[N]}(-1)^{N-|U|}\tr(M_U^N)$, of modulus at most $2^NN\|M\|_{\op}^N$. Since $\|M\|_{\op}\le2|t|Nj^{-1/3}$, we get $|R(t)|\le(4|t|Nj^{-1/3})^N/(N-1)!\le\e^{-\frac14N\log j}$ for $|t|\le j^\eta$.

\emph{The integral.} Fix $|t|\le j^\eta$. For $x\ge\frac14$ we have $|t/x|\le4j^\eta\le j^{2\eta}$, so $L(t/x)=\e^{\Phi(t/x)}$ with $\Phi=o(N)$. Put $\psi(x)=\log x-x+\Phi(t/x)/N$, analytic on $|x-1|\le\frac12$. There $\Phi(t/x)/N$ and, on $|x-1|\le\frac13$, its derivatives are $o(1)$. So $\psi$ has a critical point $x_*=1+o(1)$ with $\psi''(x_*)=-1+o(1)$. Move the segment $[\frac34,\frac54]$ to $x_*+[-\frac14,\frac14]$, adding two short connecting pieces. On the new segment $\Re(\psi(x_*+\tau)-\psi(x_*))\le-\tau^2/4$, and Laplace's method gives
\[
 \int_{x_*+[-1/4,1/4]}\e^{N\psi(x)}\frac{\dif x}{x}=(1+o(1))\sqrt{2\pi/N}\;\e^{N\psi(x_*)},
\]
of modulus $\e^{-N+o(N)}$. On the connecting pieces and for real $x\ge\frac14$ outside $[\frac34,\frac54]$, $\Re\psi(x)\le\max(\log x-x)+o(1)\le-1.02+o(1)$, and the integral to infinity converges at this rate. There remains $0<x\le\frac14$. Put $\rho=4j^\eta$. Since $L$ has degree at most $N-1$, the maximum principle applied to $z^{-(N-1)}L(z)$ outside the disc $|z|\le\rho$ gives $|L(z)|\le\e^{o(N)}\max(1,|z|/\rho)^{N-1}$. Hence $x^{N-1}|L(t/x)|\le\e^{o(N)}4^{-(N-1)}$, and $\log4>1$. So the integral in \eqref{eq:gamma} is $(1+o(1))$ times the main term. Multiplied by $N^N/(N-1)!=\e^{N+o(N)}$ it has modulus $\e^{o(N)}\ge\e^{-N}$, much larger than $|R(t)|$. Therefore $W_H(t)\ne0$.
\end{proof}

\section{Shape of the coefficients and concentration}\label{sec:concentration}

\subsection{Coefficients}
For an integer $0\le k<N$ let
\[
 q_N(k)=\frac{N^k(N-k-1)!}{(N-1)!}=\prod_{r=1}^k\Bigl(1-\frac rN\Bigr)^{-1}.
\]
The following is a case of \TF{Lemma~6.3}; we include the short proof.

\begin{lemma}\label{lem:cumulant}
Let $\chi\ge1$ be fixed, and let $f(U)=q_N\bigl(\sum_{s\in U}k_s\bigr)$, $U\subset[\chi]$, with bounded integers $k_s\ge0$. Then
\[
 \kappa=\sum_{\pi\text{ partition of }[\chi]}(-1)^{|\pi|-1}(|\pi|-1)!\prod_{B\in\pi}f(B)=O(N^{1-\chi}).
\]
\end{lemma}
\begin{proof}
We may assume $\chi\ge2$. For bounded $k$,
\[
 \log q_N(k)=\sum_{\nu=1}^{\chi}N^{-\nu}P_\nu(k)+O(N^{-\chi-1}),\qquad P_\nu(k)=\frac1\nu\sum_{r\le k}r^\nu,
\]
where $P_\nu$ is a polynomial of degree $\nu+1$ without constant term. Expand $P_\nu(\sum_{s\in U}k_s)$ into monomials and group them by the set $V\subset U$ of the indices which they involve; a monomial of $P_\nu$ involves at most $\nu+1$ indices. So $\log f(U)=\sum_{\emptyset\ne V\subset U}\psi(V)+O(N^{-\chi-1})$, where $\psi(V)$ does not depend on $U$ and $\psi(V)=O(N^{-\max(1,|V|-1)})$. Put $t_V=\e^{\psi(V)}-1$. Up to $O(N^{-\chi-1})$, $\prod_{B\in\pi}f(B)$ is the sum of $\prod_{V\in\mathcal V}t_V$ over the families $\mathcal V$ of sets each contained in a block of $\pi$. In $\kappa$, the M\"obius inversion over partitions keeps exactly the families which form a connected hypergraph on $[\chi]$. Such a family satisfies $\sum_{V\in\mathcal V}(|V|-1)\ge\chi-1$, hence $\prod_{\mathcal V}t_V=O(N^{1-\chi})$.
\end{proof}

In this subsection $\homm(F,B)$ is the sum over all maps $\varphi\colon V(F)\to[N]$ of $\prod_{uv\in F}B_{\varphi(u)\varphi(v)}$, for a multigraph $F$.

\begin{lemma}\label{lem:templates}
For fixed $i$, $[t^i]\log W_H(t)$ is a fixed finite linear combination of quantities $\homm(F,B)$, where $F$ has $i$ edges and each of its components has minimum degree at least two. The scalar in front of a term with $\chi$ components is $O_i(N^{1-\chi})$ and does not depend on $H$.
\end{lemma}
\begin{proof}
This is \TF{Lemma~6.4}, with simpler weights. For $i<N$, Lemma~\ref{lem:forest} gives
\[
 [t^i]W_H=\sum_{S}2^{P(S)}q_N(i)\prod_{e\in S}B_e,
\]
the sum over the linear forests with $i$ edges. The sum over $S$ is a sum over injective placements of a disjoint union of paths; remove injectivity by M\"obius inversion on the partitions of the vertex set, and group the paths according to the connected components of the quotient (\emph{clusters}). The weight is a product over the clusters $\gamma$ of $c_\gamma t^{|\gamma|}\homm(F_\gamma,B)$, with constants $c_\gamma$ independent of $N$, times $q_N$ at the total number of edges. By the exponential formula, $\log W_H$ is given, up to a fixed order, by the same sum with $q_N$ replaced by its joint cumulant over the clusters, which is $O(N^{1-\chi})$ by Lemma~\ref{lem:cumulant}. A loop gives zero since $B_{xx}=0$ and a vertex of degree one gives zero since the row sums of $B$ vanish.
\end{proof}

Put $\Lambda_H=\sum_{i\le\ell_0}[t^i]\log W_H(t)$.

\begin{lemma}\label{lem:shape}
There are finitely many simple graphs $F_i$, $i\in\mathcal I$, independent of $N$ and $j$, each with a cycle, such that for every $2j$-regular $H$
\[
 \Lambda_H=c_0+\sum_{i\in\mathcal I}c_i\inj(F_i,H),
\]
with $c_0,c_i$ depending only on $N,j$; if $F_i$ has $v$ vertices, $e$ edges and $\chi$ components, then $|c_i|\le CN^{1-\chi}j^{-e}$ and $v+1\le e+\chi$.
\end{lemma}
\begin{proof}
\TF{Lemma~6.5}: its proof uses only the conclusion of Lemma~\ref{lem:templates} and the identity $B_{uv}=\frac{d}{2Nj}(A_H)_{uv}-\frac1N$ $(u\ne v)$, $A_H$ the adjacency matrix.
\end{proof}

\subsection{Concentration}
\begin{proposition}\label{prop:conc}
Uniformly for $b\le j\le n$,
\begin{equation}\label{eq:conc}
 \E_{2j}\Bigl|\frac Z{z_{2j}}-1\Bigr|\le C\bigl(j^{-3/2}+N^{-2}\bigr),
\end{equation}
and, for $4j\ge n$,
\begin{equation}\label{eq:densez}
 \E_{2j}\Bigl(\frac Z{z_{2j}}-1\Bigr)^2\le CN^{-3},\qquad\log z_{2j}=\log(\pmk p^N)+\E_{2j}\Lambda_G+O(N^{-3}).
\end{equation}
\end{proposition}
\begin{proof}
The proof of \TF{Proposition~7.1} and of \TF{Lemma~7.2} applies, with Hamilton cycles in place of $2$-factors. We go through its inputs. By Lemma~\ref{lem:shape} and \TF{Proposition~4.1(6)}, $\Var_{\mu_{2j}}\Lambda_G\le Cj^{-3}$.

\emph{Dense degrees, $4j\ge n$.} Here $|B_{uv}|\le C/N$ and every component of a graph in Lemma~\ref{lem:templates} has at least as many edges as vertices, so $\Lambda_G$ is bounded on all $2j$-regular graphs. Put $\Upsilon=Z/(\pmk p^N\e^{\E\Lambda_G})$. On the graphs with $\|B_G\|_{\op}\le j^{-1/3}$, Lemma~\ref{lem:zero} gives $\Upsilon=\exp(\Lambda_G-\E\Lambda_G+O(N^{-4}))$; the other graphs have probability $\exp(-cN^{4/3})$ by \TF{Proposition~4.1(3)}, and $\Upsilon\le\e^{CN}$ always, as $Z\le\pmk$. Hence $\E\Upsilon=1+O(N^{-3})$ and $\E(\Upsilon-1)^2=O(N^{-3})$, which gives \eqref{eq:densez} and \eqref{eq:conc}.

\emph{Sparse degrees, $b\le j<n/4$.} As in \TF{\S7.2}, \eqref{eq:conc} reduces, through Lemmas~\ref{lem:zero} and~\TF{4.2}, to showing that
\[
 \nu=\E_{2j}[Z\,\ind_{\{G\text{ exceptional}\}}]/z_{2j}\le C(j^{-3/2}+N^{-2}),
\]
where $G$ is exceptional if $\|B_G\|_{\op}>2j^{-1/3}$ or $|\Lambda_G-\E_{2j}\Lambda|>1$. By the bijection before \eqref{eq:inc}, $G=G'\cup F$, where $G'$ has law $\mu_{2j-2}$ biased by $Z$ of its complement, a uniform graph of degree $D=2n-2j+2\ge3N/4$; by \eqref{eq:densez} at degree $D$ and the Cauchy--Schwarz inequality, $\nu\le(2\E_{2j-2}r)^{1/2}$, where $r(G')$ is the proportion of Hamilton cycles $F$ of the complement of $G'$ such that $G'\cup F$ is exceptional. The bound $\E_{2j-2}r\le C(N^{-4}+j^{-3})$ follows as in \TF{\S7.2}: the norm estimate uses only that the adjacency matrix of $F$ has norm $2$; the change of the counts $\inj(F_i,\cdot)$ is estimated by \TF{Proposition~4.1(2), (5), (6)} and by \TF{Lemma~7.2}, whose only property of the random cycle $F$ is that it contains a given bounded set $S$ of edges with probability at most $(8/N)^{|S|}$; this is Lemma~\ref{lem:edge}(1) applied to the complement of $G'$. The remaining step of \TF{Lemma~7.2} is the summation \OF{(9.4)}.
\end{proof}

\section{The small block}\label{sec:block}

\begin{proposition}\label{prop:block}
Uniformly along $k\to\infty$ with $k\le 2b$, $\E_{2k}(f_k-1)^2=o(1)$.
\end{proposition}

\subsection{Cells}
We use the model of \TF{\S8.1}. Let $(C_i)$ and $(C'_l)$, $i,l\in[k]$, be two ordered Hamiltonian decompositions of a $2k$-regular graph $G$. The \emph{cells} $C_i\cap C'_l$ partition the edges of $G$; we index them by $c=(i,l)$ and say that two cells are \emph{crossed} if they differ in both coordinates. A \emph{profile} $(A(v))_{v\in[N]}$ records the degree $a_c(v)\in\{0,1,2\}$ of $v$ in the cell $c$; all row and column sums of $A(v)=(a_{il}(v))$ equal $2$. Put $M_c=\sum_va_c(v)$ and $n_2(c)=\#\{v:a_c(v)=2\}$.

For a fixed profile, attach to $v$ in the cell $c$ a set of $a_c(v)$ labelled half-edges, let $S_c$ be the set of the half-edges of $c$ ($|S_c|=M_c$), and let $G_c$, $c\in[k]^2$, be independent uniform perfect matchings of the $S_c$. All probabilities below, up to the end of Section~\ref{sec:collisions}, refer to this model. The union of the $G_c$ over a row $i$, read on the vertices, is a multigraph of degree $2$ at every vertex; write $\mathcal H^{\rm row}_i$ for the event that it is a Hamilton cycle, $\mathcal H^{\rm col}_l$ similarly, $\mathcal E_{\rm row}=\bigcap_i\mathcal H^{\rm row}_i$, $\mathcal E_{\rm col}=\bigcap_l\mathcal H^{\rm col}_l$ and $\mathcal E=\mathcal E_{\rm row}\cap\mathcal E_{\rm col}$. Let $\mathcal A_c$ be the event that $G_c$, read on the vertices, has no cycle (no loop, no double edge, no longer cycle), $\mathcal A=\bigcap_c\mathcal A_c$, and $\mathcal S$ the event that the union of all cells is a simple graph. For a typical profile no cell is empty, so a cycle inside a cell cannot be a whole line, and $\mathcal E\subset\mathcal A$. As in \TF{(8.1)},
\begin{equation}\label{eq:sumsq}
 \sum_G\Col(G)^2=\sum_{(A(v))}w(A)\,\PP(\mathcal S\cap\mathcal E\mid A),\qquad w(A)=\prod_{v,c}\frac1{a_c(v)!}\prod_c(M_c-1)!!,
\end{equation}
with $w(A)=0$ if some $M_c$ is odd, and $\sum w(A)=I_k$, the Gaussian integral of \TF{(8.2)}.

A profile with all $M_c$ even is \emph{typical} if, for every cell and all $i\ne i'$, $l\ne l'$, the following hold with relative error at most $C_0N^{-1/10}$, $C_0$ a large constant:
\begin{equation}\label{eq:typical}
\begin{gathered}
 M_c=\frac{2N}k,\qquad n_2(c)=\frac N{k(2k-1)},\qquad\sum_va_{il}a_{il'}=\sum_va_{il}a_{i'l}=\frac{4N}{k(2k-1)},\\
 \sum_va_{il}a_{i'l'}=\frac{8N}{k(2k-1)}.
\end{gathered}
\end{equation}
By \TF{Lemma~8.3}, profiles which are not typical carry at most a proportion $\exp(-N^{1/10})$ of $I_k$.

\subsection{The three inputs}
Let $\rowP=\rowP(N,k)=\frac{\sqrt\pi}{2\sqrt N}\sqrt{\frac{2k-1}{2k-2}}\bigl(\frac k{k-1}\bigr)^{(k-1)/2}$. Uniformly over typical profiles and $3\le k\le2b$ we shall prove:
\begin{enumerate}
\item (Section~\ref{sec:rows}) $\PP(\mathcal A)=\bigl(\frac{2k-2}{2k-1}\bigr)^{k^2/2}(1+o(1))$, and for every row or column $\PP(\mathcal H)=\rowP\,\PP(\mathcal A_{\rm line})\,(1+O(kN^{-1/10}))$, where $\mathcal A_{\rm line}$ is the intersection of the $\mathcal A_c$ over the cells of that line;
\item (Section~\ref{sec:decoupling}) $\PP(\mathcal E)\,\PP(\mathcal A)=(1+o(1))\,\PP(\mathcal E_{\rm row})\,\PP(\mathcal E_{\rm col})$;
\item (Section~\ref{sec:collisions}) if $\mathcal S_\times$ is the event that no two crossed cells have a common edge, $\PP(\mathcal S_\times\mid\mathcal E)=(1+o(1))\exp\bigl(-(k^2-k-\tfrac14+\tfrac1{4(2k-1)^2})\bigr)$.
\end{enumerate}

\begin{proof}[Proof of Proposition~\ref{prop:block} from (1)--(3)]
The events $\mathcal H^{\rm row}_i$, $i\in[k]$, involve disjoint sets of cells, hence are independent, and similarly for the columns. So by (1) and (2),
\[
 \PP(\mathcal E)=(1+o(1))\,\rowP^{2k}\,\PP(\mathcal A),
\]
as $k^2N^{-1/10}\to0$. Now $\PP(\mathcal A)=\exp(-\frac k4-\frac3{16}+o(1))$ and $\rowP^{2k}=(\sqrt\pi/(2\sqrt N))^{2k}\e^{k+o(1)}$, for $k\to\infty$. Since $\mathcal S\subset\mathcal S_\times$, and since the last term of the exponent in (3) tends to $0$ when $k\to\infty$, (3) gives
\begin{align*}
 \PP(\mathcal S\cap\mathcal E)\le\PP(\mathcal S_\times\cap\mathcal E)
 &=(1+o(1))\Bigl(\frac{\sqrt\pi}{2\sqrt N}\Bigr)^{2k}\exp\Bigl(-k^2+\frac{7k}4+\frac1{16}\Bigr)\\
 &=(1+o(1))\,q^{2k}\exp\Bigl(-k^2+\frac k4+\frac1{16}\Bigr),\qquad q=\frac{\e^{3/4}\sqrt\pi}{2\sqrt N}.
\end{align*}
Atypical profiles contribute at most $I_k\exp(-N^{1/10})$ to \eqref{eq:sumsq}, which is negligible against $I_kq^{2k}\e^{-k^2}$. Hence
\[
 \sum_G\Col(G)^2\le(1+o(1))\,I_k\,q^{2k}\exp\Bigl(-k^2+\frac k4+\frac1{16}\Bigr).
\]
Let $C_k^{(2)}=\jj^k\exp(-k(k-1)+O(k^3/N))$ be the number of $k$-tuples of disjoint $2$-factors, denoted $C_k$ in \TF{\S3}. The computation which ends \TF{\S8} (there $\exp(-k^2+\frac k4+\frac1{16})$ is the probability of simplicity) shows that
\[
 \Nr_{2k}\,I_k\exp\Bigl(-k^2+\frac k4+\frac1{16}\Bigr)=(1+o(1))\,\bigl(C_k^{(2)}\bigr)^2 .
\]
By Lemma~\ref{lem:smallcounts} and $\pmk/\jj=q(1+O(1/N))$ we have $C_k=(1+o(1))\,q^kC_k^{(2)}$. Therefore
\[
 \E_{2k}f_k^2=\frac{\Nr_{2k}\sum_G\Col(G)^2}{(\Nr_{2k}P_k)^2}\le\frac{(1+o(1))\,q^{2k}(C_k^{(2)})^2}{C_k^2}=1+o(1),
\]
using $\Nr_{2k}P_k=C_k(1+o(1))$. Since $\E_{2k}f_k=C_k/(\Nr_{2k}P_k)\to1$, the proposition follows.
\end{proof}

\section{One line: acyclicity and Hamiltonicity}\label{sec:rows}

Fix a typical profile and $3\le k\le 2b$.

\subsection{Cells without cycle}
\begin{lemma}\label{lem:acyc}
Let a cell have $2h$ vertices of degree one and $n_2$ vertices of degree two. Then
\begin{equation}\label{eq:acyc}
 \PP(\mathcal A_c)=\prod_{t=0}^{n_2-1}\frac{2h+2t}{2h+2t+1}.
\end{equation}
Conditionally on $\mathcal A_c$, the matching of the $2h$ half-edges at vertices of degree one, obtained by contracting the paths, is uniform.
\end{lemma}
\begin{proof}
An acyclic matching consists of $h$ paths pairing the $2h$ half-edges of degree one, in one of $(2h-1)!!$ ways, into which the vertices of degree two are inserted one after another, each in one of two orientations into one of the edges present: $2h+2t$ choices for the $(t+1)$-st one (there are then $h+t$ edges). The total number of matchings is $(2h+2n_2-1)!!$. The number of insertions does not depend on the initial matching.
\end{proof}

For a typical profile, $h=(M_c-2n_2)/2=\frac{N(2k-2)}{k(2k-1)}(1+O(N^{-1/10}))$ and $n_2/h=\frac1{2k-2}(1+O(N^{-1/10}))$, so \eqref{eq:acyc} is $(h/(h+n_2))^{1/2}(1+O(1/h))=\sqrt{\frac{2k-2}{2k-1}}\,(1+O(N^{-1/10}))$. Taking the product over the $k^2$ independent cells gives the first claim of~(1).

\subsection{Eulerian circuits}
Let $D$ be a finite directed multigraph (loops allowed) in which every vertex $v$ has in-degree and out-degree $d_v\ge1$. Its Laplacian $\mathsf L(D)$ has $(u,u)$ entry $d_u$ minus the number of loops at $u$, and $(u,w)$ entry minus the number of arcs from $u$ to $w$. Its row and column sums vanish, so all its principal cofactors are equal; call this number $\Delta(D)$. A \emph{circuit} of $D$ is a cyclic permutation $\sigma$ of the set of arcs such that $\sigma a$ starts where $a$ ends. The following is the classical BEST formula; we include a short proof.

\begin{lemma}\label{lem:best}
The number of circuits of $D$ is $\Delta(D)\prod_v(d_v-1)!$.
\end{lemma}
\begin{proof}
Induction on the number of arcs. If $D$ has one vertex, there are $(d_v-1)!$ circuits and $\Delta=1$. If there are several vertices and only loops, both sides vanish. Otherwise let $a$ be an arc from $x$ to $y\ne x$. In a circuit, $\sigma a$ is an arc $e\ne a$ starting at $y$; replacing $a$ and $e$ by one arc from $x$ to the end of $e$ gives a digraph $D_e$ with balanced degrees, and the circuits with $\sigma a=e$ are in bijection with the circuits of $D_e$. Compute all cofactors by deleting the row and column of $x$. Then $\mathsf L(D_e)$ differs from $\mathsf L(D)$ only in the row of $y$, from which the row contribution $\mathbf e_y-\mathbf e_{{\rm end}(e)}$ of $e$ is removed. If $d_y\ge2$, the degree of $y$ in $D_e$ is $d_y-1$, and by linearity of the determinant in the row of $y$, $\sum_e\Delta(D_e)=(d_y-1)\Delta(D)$, because the row of $y$ in $\mathsf L(D)$ is the sum of these $d_y$ contributions. So the number of circuits is $\sum_e\Delta(D_e)\prod_v(d_v-1)!/(d_y-1)$, as required. If $d_y=1$, then $e$ is unique, $y$ disappears in $D_e$, and since $a$ is the only arc into $y$ and $x$ has been deleted, the column of $y$ in the cofactor of $D$ has a single nonzero entry, equal to $1$, on the diagonal; hence $\Delta(D)=\Delta(D_e)$.
\end{proof}

\subsection{The probability that a line is a Hamilton cycle}
By symmetry take a row; let $G_1,\dots,G_k$ be its cells and write $\mathcal H$, $\mathcal A_{\rm line}$ for the events of Section~\ref{sec:block}. A vertex has in this row either both half-edges in one cell, or one half-edge in each of two cells $j,j'$; let $m_{jj'}$ be the number of vertices of the second kind, so that by \eqref{eq:typical} $m_{jj'}=m(1+O(N^{-1/10}))$ with $m=\frac{4N}{k(2k-1)}$. Let $H$ be the multigraph on $[k]$ with $m_{jj'}$ edges between $j$ and $j'$, let $2k_j=\sum_{j'}m_{jj'}$ and $N'=\sum_jk_j$, the number of edges of $H$. We have $\mathcal H\subset\mathcal A_{\rm line}$. Conditionally on $\mathcal A_{\rm line}$, by Lemma~\ref{lem:acyc} the contracted matchings $\widehat G_j$ of the $2k_j$ half-edges are independent and uniform, and $\mathcal H$ is the event that together with the vertices of the second kind they form a single cycle.

Such a configuration, traversed in one of its two directions, orients every edge of $H$ so that in-degree and out-degree at $j$ are both $k_j$ (call the orientation $o$ \emph{balanced}), and then $\widehat G_j$ is a bijection from the arcs entering $j$ to the arcs leaving $j$: together they form a circuit of $D=H_o$. This correspondence between (configuration, direction) and (balanced orientation, circuit) is bijective. Hence by Lemma~\ref{lem:best}
\begin{equation}\label{eq:lineexact}
 \PP(\mathcal H\mid\mathcal A_{\rm line})=\frac12\Bigl(\prod_{j=1}^k\frac{(k_j-1)!}{(2k_j-1)!!}\Bigr)2^{N'}I,\qquad I=\E_o\bigl[\Delta(H_o)\ind_{\{o\text{ balanced}\}}\bigr],
\end{equation}
where $o$ is a uniform orientation of the edges of $H$. Here $(k_j-1)!/(2k_j-1)!!=\sqrt{\pi/k_j}\,2^{-k_j}(1+O(1/k_j))$ and $\sum_jk_j=N'$.

\emph{Fourier inversion.} Put $\theta_k=0$ and $\phi_e=(\theta_u-\theta_v)/2$ for an edge $e=uv$ of $H$ with a reference direction $u\to v$, and $\epsilon_e=\pm1$ according to whether $o$ agrees with it. Then
\[
 I=\frac1{(2\pi)^{k-1}}\int_{[-\pi,\pi]^{k-1}}\E_o\Bigl[\Delta(H_o)\prod_e\e^{\mathrm i\epsilon_e\phi_e}\Bigr]\dif\theta .
\]
We compute $\Delta$ by deleting the row and column $k$. Write $\mathsf L^{(k)}(H_o)=U^{\T}V$, where $U$ and $V$ have one row for each edge $e$, namely $\mathbf e_t$ and $\mathbf e_t-\mathbf e_h$ for the tail $t$ and head $h$ of $e$ in $o$ (coordinate $k$ omitted). By the Cauchy--Binet formula,
\begin{equation}\label{eq:CB}
 \Delta(H_o)=\sum_{|T|=k-1}\det U_T\det V_T,
\end{equation}
over sets $T$ of edges; each term depends only on the orientations of the edges of $T$, both determinants lie in $\{0,\pm1\}$, and $|\det V_T|$ does not depend on $o$.

\emph{The tail.} By \eqref{eq:CB} and independence, the integrand has modulus at most $\sum_T\prod_{e\notin T}|\cos\phi_e|$, over at most $N^{k}$ sets $T$. For the edges between $j<k$ and $k$ we have $\phi_e=\pm\theta_j/2\in[-\pi/2,\pi/2]$, so $|\cos\phi_e|\le\e^{-\theta_j^2/8}$; all other cosines are bounded by $1$. A set $T$ contains at most $k-1$ of these edges, so the integrand is at most $N^k\exp\bigl(-\sum_j(m_{jk}-k)\theta_j^2/8\bigr)$. If $\|\theta\|_\infty>\varrho$, where $\varrho^2=64k(\log N)/m$, this is at most $N^{-3k}$.

\emph{The centre.} Let $\|\theta\|_\infty\le\varrho$. The cosines do not vanish, and under the tilted weights the edges are independent with $\PP(\epsilon_e=1)=(1+\mathrm i\tan\phi_e)/2$. The mean of $\mathbf e_t(\mathbf e_t-\mathbf e_h)^{\T}$ over the orientation of one edge again has rank one, since $\mathbf e_t-\mathbf e_h$ only changes sign with the orientation; hence, by independence and the Cauchy--Binet formula applied to these means,
\[
 \E_o\Bigl[\Delta(H_o)\prod_e\e^{\mathrm i\epsilon_e\phi_e}\Bigr]=\Bigl(\prod_e\cos\phi_e\Bigr)\det\Bigl(\tfrac12\mathsf L_H+\mathrm iD(\theta)\Bigr),
\]
where $\mathsf L_H$ is the Laplacian of the undirected graph $H$ without row and column $k$, and $D(\theta)=\frac12\sum_e\tan\phi_e\,(\mathbf e_u+\mathbf e_v)(\mathbf e_u-\mathbf e_v)^{\T}$ (coordinate $k$ omitted), which is odd in $\theta$ and has absolute row and column sums at most $2mk\varrho$. As a quadratic form $\mathsf L_H\ge\min_jm_{jk}$, so $\|\mathsf L_H^{-1}D\|_{\op}\le3k\varrho$. Hence
\[
 \det\Bigl(\tfrac12\mathsf L_H+\mathrm iD\Bigr)=2^{-(k-1)}\det \mathsf L_H\;\bigl(1+\mathrm i\,\tau(\theta)+O(N^{-9/10})\bigr),
\]
where $\tau(\theta)=\tr((\mathsf L_H/2)^{-1}D(\theta))$ is real and odd, because $k^{C}\varrho^2=O(N^{-9/10})$ for every fixed $C\le7$. Moreover $\prod_e\cos\phi_e=\exp\bigl(-\theta^{\T}\mathsf L_H\theta/8+O(N\varrho^4)\bigr)$ and $N\varrho^4=o(N^{-9/10})$. The odd term integrates to zero, and the Gaussian mass of $\mathsf L_H/4$ outside the cube is negligible. Therefore
\[
 I=\frac{\sqrt{\det\mathsf L_H}}{(2\pi)^{(k-1)/2}}\bigl(1+O(N^{-4/5})\bigr),
\]
the tail being negligible since $\det \mathsf L_H\ge1$.

\emph{The profile.} Inserting this in \eqref{eq:lineexact} gives $\PP(\mathcal H\mid\mathcal A_{\rm line})=\frac{\sqrt\pi}2\Bigl(\frac{\det\mathsf L_H}{2^{k-1}\prod_jk_j}\Bigr)^{1/2}(1+O(kN^{-1/10}))$. The quadratic form of $\mathsf L_H$ is $1+O(N^{-1/10})$ times that of $m(kI-\mathbf J)$ (size $k-1$), whose determinant is $m^{k-1}k^{k-2}$; hence $\det \mathsf L_H=m^{k-1}k^{k-2}(1+O(kN^{-1/10}))$. Also $k_j=\frac{(k-1)m}2(1+O(N^{-1/10}))$. So the quotient is $\frac{2k^{k-2}}{(k-1)^km}(1+O(kN^{-1/10}))$, and with the value of $m$ one finds $\PP(\mathcal H\mid\mathcal A_{\rm line})=\rowP\,(1+O(kN^{-1/10}))$. Since $\mathcal H\subset\mathcal A_{\rm line}$, this is~(1).

\section{Two matchings and a random one}\label{sec:matchings}

In this section $M_1,M_2$ are perfect matchings of $[2k]$ and $G$ is a uniform one. We say that $G$ \emph{closes} $M$ if $M\cup G$ is one cycle (of length two if $k=1$). This has probability $p_k=\prod_{i=2}^k\frac{2i-2}{2i-1}$, and $1/(2\sqrt k)\le p_k\le1$. Let
\[
 R(M_1,M_2)=\PP(G\text{ closes }M_1\text{ and }M_2)/p_k^2,\qquad c(M_1,M_2)=|M_1\cap M_2|.
\]
By symmetry $R$ depends only on the \emph{type} of $M_1\cup M_2$, the partition $\lambda$ of $k$ whose parts are the half-lengths of its cycles (a common edge is a part $1$); we write $R_k(\lambda)$. Clearly $R\le1/p_k\le2\sqrt k$.

\begin{theorem}\label{thm:H}
There is an absolute constant $C$ such that $|R_k(\lambda)-1|\le C/k$ if $\lambda$ has no part $1$, and $|R_k(\lambda)-1|\le C(1+c)/k$ if $\lambda$ has $c\le k/2$ parts $1$.
\end{theorem}
For pairs with at most $k/40$ cycles an error term of this order is due to Kim and Wormald \cite{KW}, as quoted in \cite{Laeder}; see the discussion in the introduction, which also explains why we state the theorem for all pairs with $c\le k/2$: as far as we know, the bound had not been obtained for them without a condition on the number of cycles. When there is only one cycle, the bound can also be deduced from a note in a public repository \cite{S0265} on independent random matchings (apply it to the three pairs of a triple), whose proof we have not checked. The rest of the section, except the last lemma, proves Theorem~\ref{thm:H}.

\subsection{A recursion}
Fix a vertex $v$ and reveal its partner $u$ in $G$. If $k\ge2$, then $u$ must differ from $M_1v$ and $M_2v$. Removing $u,v$ and matching their partners in $M_i$ with each other gives $M_i'$, and $G$ closes $M_i$ if and only if $G\setminus uv$ closes $M_i'$. Hence, with $\vartheta_k=(2k-1)/(2k-2)^2$,
\begin{equation}\label{eq:rec}
 R_k(M_1,M_2)=\vartheta_k\sum_{u}R_{k-1}(M_1',M_2'),\qquad R_1=1 .
\end{equation}
Let $\lambda=(a,\rho)$, where $a$ is the half-length of the cycle of $v$. If $a=1$, there are $2k-2$ choices of $u$, all leading to $\rho$; hence
\begin{equation}\label{eq:ones}
 R_k(1,\rho)=\Bigl(1+\frac1{2k-2}\Bigr)R_{k-1}(\rho).
\end{equation}
If $a\ge2$ there are $2k-3$ choices and $\vartheta_k(2k-3)=1-(2k-2)^{-2}$. They are: for each part $e$ of $\rho$, $2e$ choices of $u$ in that cycle, giving the merged part $a+e-1$; $a-1$ choices of $u$ at even distance from $v$ in the cycle of $v$, giving $a\to a-1$; and, for each $1\le i\le a-2$, one choice at odd distance, which splits $a\to(i,a-1-i)$. The part $a$, that is the vertex $v$, may be chosen freely at each step. Note that \eqref{eq:rec} shows $R_k(\lambda)>0$.

This recursion is known: it is the case $\alpha=2$ of \cite[Theorem~2]{KV}, proved there combinatorially in \S4.2.2, and the rule \eqref{eq:ones} for the parts equal to $1$ is contained in \cite[Remark~2]{KV}. The bound $R\le9/8$ for $c=0$ is stated, with a proof, in the unreviewed draft \cite{Laeder}. The short proofs above are given for completeness.

\subsection{Boundedness, and merging two cycles}
Let $K_j$ be the maximum of $R_i(\lambda)$ over $i\le j$ and $\lambda$ without part $1$. Among all the outcomes of one step from such a $\lambda$, at most two contain parts $1$, and at most two such parts are created in one outcome; by \eqref{eq:ones} each costs a factor $1+O(1/j)$. So $K_j\le K_{j-1}(1+O(j^{-2}))$ for $j$ large, and $K=\sup_jK_j<\infty$.

For $\rho$ without part $1$ and $j=a+b+|\rho|$ let $\Delta_j(a,b;\rho)=|R_j(a,b,\rho)-R_j(a+b,\rho)|$, let $d_j$ be its supremum over $a,b\ge2$, and $e_j$ its supremum over $a=1$, $b\ge1$. These numbers are bounded.

\begin{lemma}\label{lem:merge}
$d_j=O(1/j)$ and $e_j=O(1/j)$.
\end{lemma}
\begin{proof}
\emph{$e_j$ in terms of $d$.} Apply \eqref{eq:ones} to $R_j(1,b,\rho)$ and \eqref{eq:rec} to $R_j(b+1,\rho)$, with $v$ in the part $b+1$. The first equals $\vartheta_j(2|\rho|+2b)R_{j-1}(b,\rho)$. The second is $\vartheta_j$ times the sum of $2e\,R_{j-1}(b+e,\rho-e)$ over $e\in\rho$, of $b$ copies of $R_{j-1}(b,\rho)$, and of $R_{j-1}(i,b-i,\rho)$ for $1\le i\le b-1$. Matching term by term, one term $R_{j-1}(b,\rho)$ remains unmatched and
\[
 e_j(b)\le\vartheta_j\Bigl(\sum_{e\in\rho}2e\,\Delta_{j-1}(e,b;\rho-e)+\sum_{i=1}^{b-1}\Delta_{j-1}(i,b-i;\rho)+R_{j-1}(b,\rho)\Bigr).
\]
The number of differences, with multiplicity, is at most $2j-3$. If $b\ge2$, all of them are of type $d_{j-1}$ except two bounded ones, so $e_j(b)\le d_{j-1}+O(1/j)$. If $b=1$, they are of type $e_{j-1}(e)$ with $e\ge2$, hence $e_j(1)\le d_{j-2}+O(1/j)$. So $e_j\le\max(d_{j-1},d_{j-2})+O(1/j)$.

\emph{The recursion for $d_j$.} Let $2\le a\le b$, and apply \eqref{eq:rec} to $(a,b,\rho)$ with $v$ in the part $a$, and to $(n,\rho)$, $n=a+b$, with $v$ in the part $n$. Both sides have $2j-3$ outcomes. We pair them.
\begin{itemize}
\item Merging with $e\in\rho$ on both sides: $(a+e-1,b,\rho-e)$ against $(n+e-1,\rho-e)$.
\item Of the $2b$ merges of $a$ with $b$, $n-1$ are paired with the $n-1$ outcomes $(n-1,\rho)$ of the other side: identical.
\item The splits $(i,a-1-i,b,\rho)$, $1\le i\le a-2$, against the split $(i,n-1-i,\rho)$ of the other side.
\end{itemize}
There remain $b-a+1$ copies of $(n-1,\rho)$ and $a-1$ copies of $(a-1,b,\rho)$ on the left, and the splits $(i,n-1-i,\rho)$, $a-1\le i\le n-2$, on the right. The splits $i=a-1$ and $i=b$ give $(a-1,b,\rho)$ and are paired with copies of it (only one of them if $a=2$, where there is only one copy). The rest is paired arbitrarily, a copy of $(a-1,b,\rho)$ being compared with a split through $(n-1,\rho)$. This gives
\begin{multline*}
 \Delta_j(a,b;\rho)\le\vartheta_j\Bigl(\sum_{e\in\rho}2e\,\Delta_{j-1}(a+e-1,b;\rho-e)+\sum_{i=1}^{a-2}\Delta_{j-1}(a-1-i,b;\rho+i)\\
 +\sum_{i\in J}\Delta_{j-1}(i,n-1-i;\rho)+(a-3)^+\Delta_{j-1}(a-1,b;\rho)\Bigr),
\end{multline*}
where $J=\{a,\dots,n-2\}\setminus\{b\}$ if $a\ge3$ and $J=\{2,\dots,b\}$ if $a=2$. The total number of differences is $2|\rho|+2a+b-7=2j-b-7$ if $a\ge3$, and $2j-b-5$ if $a=2$; in all cases at most $2j-7$, and $\vartheta_j\le 1/(2j-3)$. This is the contraction. At most three of the differences involve a part $1$ (the splits $i=1$ and $i=a-2$ in the first sum over $i$, and $i=n-2$ in the second). Removing a common part $1$ by \eqref{eq:ones} where necessary, each of these is at most $(1+O(1/j))\max(d_{j-2},e_{j-1},e_{j-2})$, hence at most $(1+O(1/j))\max_{2\le r\le4}d_{j-r}+O(1/j)$.

Suppose $d_i\le A/i$ for $i<j$. Then
\[
 d_j\le\Bigl(1-\frac4{2j-3}\Bigr)\frac A{j-1}+\frac{C_1A}{j^3}+\frac{C_2}{j^2}\le\frac Aj-\frac A{j^2}+\frac{C_3A}{j^3}+\frac{C_2}{j^2},
\]
which is at most $A/j$ if $A\ge 2C_2$ and $j\ge j_0=2C_3$. Choose $A$ also so large that $d_j\le A/j$ for $j<j_0$. The bound for $e_j$ follows.
\end{proof}

\subsection{Reducing the number of cycles}
Let $\lambda$ be a partition of $k$ without part $1$, $k$ large, and $m=\lfloor k/4\rfloor$. Starting from $\lambda^{(k)}=\lambda$, define a Markov chain: from $\lambda^{(j)}$, a partition of $j$, choose a smallest part $a$, choose the partner $u$ uniformly among the allowed ones, and let $\lambda^{(j-1)}$ be the result. By \eqref{eq:rec},
\[
 R_k(\lambda)=\E\bigl[W\,R_m(\lambda^{(m)})\bigr],\qquad W=\prod_{j=m+1}^kw_j,
\]
with $w_j=1-(2j-2)^{-2}$ if the chosen part is $\ge2$, and $w_j=1+(2j-2)^{-1}$ if it is $1$.

(a) Let $\ell$ be the number of parts of $\lambda^{(j)}$; then $a\le j/\ell$. If $a\ge2$ and $\ell\ge2$, a merge ($\ell\to\ell-1$) has probability $\frac{2(j-a)}{2j-3}\ge1-\frac1\ell$, and a split ($\ell\to\ell+1$) has probability $\frac{a-2}{2j-3}\le\frac a{2j}\le\frac1{2\ell}$. If $a=1$, then $\ell\to\ell-1$. Hence for $\ell\ge40$ the expectation of $8^{\ell'-\ell}$, $\ell'$ the new number of parts, is at most $\frac18+\frac5\ell\le\frac14$, and in general $\E[8^{\ell'}\mid\lambda^{(j)}]\le\frac14 8^{\ell}+8^{40}$. Iterating and using $\ell(\lambda)\le k/2$ and $k-m\ge 3k/4$ gives $\E\,8^{\ell(\lambda^{(m)})}\le4^{-(k-m)}8^{k/2}+2\cdot8^{40}\le1+2\cdot8^{40}$. So all moments of $\ell(\lambda^{(m)})$ are bounded.

(b) Let $T$ be the number of steps at which the chosen part is $1$. Initially there is no part $1$, and each such step removes one; so $T$ is at most the number of parts $1$ created along the way, whose expectation is at most $\sum_{j>m}\frac2{2j-3}=O(1)$. Also $W$ is bounded and $|\log W|\le C(T+1)/m$. Hence $\E|W-1|=O(1/k)$.

(c) Let $r_j=R_j((j))$. By \eqref{eq:ones} and Lemma~\ref{lem:merge}, $|r_j-r_{j-1}|=O(1/j)$. Let $\mu$ be a partition of $m$ with $\ell$ parts, $c$ of which equal $1$. If $c\le m/2$, remove them by \eqref{eq:ones} (a factor $1+O(c/m)$), merge the other parts one by one (each at a cost $O(1/m)$, Lemma~\ref{lem:merge}) and compare $r_{m-c}$ with $r_m$: the result is $|R_m(\mu)-r_m|\le C\ell/m$. If $c>m/2$, then $|R_m(\mu)-r_m|\le 2\sqrt m+K\le C\ell^2/m$. In all cases it is at most $C\ell^2/m$.

Combining (a), (b) and (c): uniformly in $\lambda$ without part $1$,
\begin{equation}\label{eq:almost}
 |R_k(\lambda)-r_m|\le\E\bigl[W\,|R_m(\lambda^{(m)})-r_m|\bigr]+r_m\,\E|W-1|=O(1/k).
\end{equation}

\subsection{Normalisation}
\begin{proof}[Proof of Theorem~\ref{thm:H}]
If $M_2$ is uniform and independent of $G$, then $\E_{M_2}R_k(M_1,M_2)=1$. Let $c=c(M_1,M_2)$; then $\E c=\frac k{2k-1}$ and $\E c(c-1)=\frac{k(k-1)}{(2k-1)(2k-3)}\le1$. If $c\le k/2$, removing the common edges by \eqref{eq:ones} and applying \eqref{eq:almost} in size $k-c$ gives $R_k=(1+O(c/k))(r_{m'}+O(1/k))$ with $m'=\lfloor(k-c)/4\rfloor$, and $|r_{m'}-r_m|=O((c+4)/k)$. So $R_k=r_m+O((1+c)/k)$. If $c>k/2$, which has probability $O(k^{-2})$, then $R_k\le2\sqrt k$. Averaging gives $1=r_m+O(1/k)$. With \eqref{eq:almost} this is the first statement, and \eqref{eq:ones} gives the second. Bounded values of $k$ are covered by $R\le2\sqrt k$.
\end{proof}

\subsection{The probability of one edge}
We now state the consequence used later, for matchings of an arbitrary finite set $S$, $|S|=2\kappa\ge4$. Let $\mathcal G(S;M_1,M_2)$ be the set of matchings of $S$ closing $M_1$ and $M_2$, and $Q(S;M_1,M_2)$ its number; it is positive.

\begin{lemma}\label{lem:edgeratio}
There is an absolute constant $C$ such that for distinct $x,y\in S$,
\[
 \#\{G\in\mathcal G(S;M_1,M_2):xy\in G\}=\frac{Q(S;M_1,M_2)}{2\kappa-2}\,(1+\delta_{xy}),
\]
where $1+\delta_{xy}=0$ if $xy\in M_1\cup M_2$, and otherwise: $\delta_{xy}=0$ if $x$ or $y$ lies on a common edge of $M_1,M_2$, and $|\delta_{xy}|\le C/\mathsf m$ if not, where $2\mathsf m$ is the number of points of $S$ on no common edge.
\end{lemma}
\begin{proof}
Put $\psi_k(\lambda)=p_kR_k(\lambda)$, so that $Q=(2\kappa-1)!!\,p_\kappa^2R=2^{\kappa-1}(\kappa-1)!\,\psi$. By \eqref{eq:ones}, $\psi$ is unchanged when a part $1$ is removed. Hence $\psi=\psi_{\mathsf m'}(\lambda')$, where $\lambda'$ consists of the parts $\ge2$ and $\mathsf m'=|\lambda'|=\mathsf m$, and $\psi=1$ if $\mathsf m=0$. By Theorem~\ref{thm:H} and positivity, $\psi=p_{\mathsf m}(1+O(1/\mathsf m))$ and $\psi\ge c_0p_{\mathsf m}$ for $\mathsf m\ge1$.

For $xy\notin M_1\cup M_2$, the matchings in question are $xy\cup G'$ with $G'\in\mathcal G(S\setminus\{x,y\};M_1',M_2')$, so their number divided by $Q$ is $\psi'/(\psi\,(2\kappa-2))$. If $x$ lies on a common edge $xw$, then $M_1',M_2'$ are obtained from the restrictions of $M_1,M_2$ to $S\setminus\{x,w\}$ by renaming $y$ into $w$; so $\psi'=\psi$. Otherwise, the description of the outcomes after \eqref{eq:ones} shows that the sum $\mathsf m$ of the parts $\ge2$ changes to some $\mathsf m''\in[\mathsf m-3,\mathsf m]$. Since $p_{\mathsf m''}=p_{\mathsf m}(1+O(1/\mathsf m))$, we get $\psi'/\psi=1+O(1/\mathsf m)$ for large $\mathsf m$, and $\psi'/\psi$ is bounded for bounded $\mathsf m$.
\end{proof}

\section{Decoupling of rows and columns}\label{sec:decoupling}

We prove input~(2) of Section~\ref{sec:block}. Fix a typical profile and $3\le k\le2b$. Let $\tau=(G_c)$ and $\tau'=(G'_c)$ be two independent copies of the model, and for a set $U$ of cells let $\mathcal Z_U$ be the event that all rows of $\tau$ are Hamilton cycles, and all columns of the tuple $\tau_U$ which agrees with $\tau$ on $U$ and with $\tau'$ outside $U$. Then $\PP(\mathcal Z_\emptyset)=\PP(\mathcal E_{\rm row})\PP(\mathcal E_{\rm col})$ and $\PP(\mathcal Z_{\rm all})=\PP(\mathcal E)$.

\subsection{One step}
Let $\beta\notin U$ be a cell, $2\kappa=|S_\beta|$, and let $2h$ be the number of its half-edges at vertices of degree one in $\beta$. Fix all matchings other than $G_\beta,G'_\beta$. The other cells of the row of $\beta$ then pair the elements of $S_\beta$ by paths, which defines a matching $M_1$ of $S_\beta$ (the two half-edges in $\beta$ of a vertex of degree two being paired through that vertex); likewise the other cells of the column of $\beta$ in $\tau_U$ define $M_2$. (If these rests of lines contain a cycle or miss a vertex, both events below are empty.) Thus a vertex of degree two in $\beta$ contributes a common edge of $M_1$ and $M_2$. The row is Hamiltonian if and only if $G_\beta$ closes $M_1$, and in $\mathcal Z_U$ the column is Hamiltonian if and only if $G'_\beta$ closes $M_2$, while in $\mathcal Z_{U\cup\{\beta\}}$ it is $G_\beta$ which has to close $M_2$. Counting gives
\[
 \PP(\mathcal Z_{U\cup\{\beta\}})=\PP(\mathcal Z_U)\;\E\bigl[R(M_1,M_2)\bigm|\mathcal Z_U\bigr],
\]
with $R$ as in Section~\ref{sec:matchings}, $k$ replaced by $\kappa$. Let $M_1^\circ,M_2^\circ$ be the restrictions to the $2h$ half-edges of degree one (they are matchings of this set). By \eqref{eq:ones}, $p_\kappa R(M_1,M_2)=p_hR(M_1^\circ,M_2^\circ)$, and by \eqref{eq:acyc}, $\PP(\mathcal A_\beta)=p_\kappa/p_h$. Hence
\begin{equation}\label{eq:step}
 \PP(\mathcal A_\beta)\,\PP(\mathcal Z_{U\cup\{\beta\}})=\PP(\mathcal Z_U)\;\E\bigl[R(M_1^\circ,M_2^\circ)\bigm|\mathcal Z_U\bigr].
\end{equation}
By induction all $\PP(\mathcal Z_U)$ are positive. It suffices to prove that, uniformly,
\begin{equation}\label{eq:Rerr}
 \E\bigl[|R(M_1^\circ,M_2^\circ)-1|\bigm|\mathcal Z_U\bigr]=O(kN^{-1/10}),
\end{equation}
since multiplying \eqref{eq:step} over the $k^2$ cells, added one at a time, then gives $\PP(\mathcal A)\PP(\mathcal E)=\PP(\mathcal E_{\rm row})\PP(\mathcal E_{\rm col})(1+O(k^3N^{-1/10}))$.

\subsection{Common edges}
Let $e=c(M_1^\circ,M_2^\circ)$ and $\ell=\lfloor N^{1/10}\rfloor$. For a half-edge $x$ of degree one in $\beta$, the partner $M_1^\circ x$ is reached by a path of the rest of the row; say that $x$ is \emph{short} if this path has at most $\ell$ edges. The paths are disjoint and a row has $N$ edges, so at most $2N/\ell$ half-edges are not short. Let $\mathsf n$ be the number of short $x$ with $M_1^\circ x=M_2^\circ x$. Then $e\le N/\ell+\mathsf n/2$. For a typical profile $N/(2k)\le h\le\kappa$, so $N/\ell=o(h)$, and $e>h/2$ forces $\mathsf n>h/2$. By Theorem~\ref{thm:H} if $e\le h/2$, and by $R\le2\sqrt h$ otherwise,
\begin{equation}\label{eq:Rbound}
 |R-1|\le\frac{C(1+e)}h+3\sqrt h\,\ind_{\{\mathsf n>h/2\}}\le\frac{C(1+N/\ell+\mathsf n)}h+\frac{6\mathsf n}{\sqrt h}.
\end{equation}

\begin{lemma}\label{lem:explore}
$\E[\mathsf n\mid\mathcal Z_U]\le C\ell$.
\end{lemma}
\begin{proof}
Condition on all the matchings of $\tau,\tau'$ except those of $\tau$ in the cells of the row of $\beta$ other than $\beta$. Then $M_2$ is fixed. Under $\mathcal Z_U$, the remaining matchings are restricted by: the row is Hamiltonian; and, for those cells $c$ which lie in $U$, the column of $c$ in $\tau_U$ is Hamiltonian, a condition on $G_c$ alone. Fix $x$ and let $y=M_2^\circ x$. Follow the row from $x$: the other half-edge of the row at the vertex of $x$ is a point $z_1$ of some cell $c_1\ne \beta$; reveal its partner $w_1$. If the vertex of $w_1$ has a half-edge in $\beta$, the path ends; otherwise continue with the other half-edge $z_2$ at that vertex, and so on. We have $M_1^\circ x=y$ only if at some step $w_s$ is the fixed point $y^*$, the other half-edge of the row at the vertex of $y$.

Consider step $s\le\ell$ in the cell $c=c_s$, conditionally on what has been revealed. Condition further on the other cells. Then $G_c$ is uniform among the matchings which contain the edges already revealed, close the matching given by the rest of the row and, if $c\in U$, the matching given by the rest of its column. Contracting the revealed edges leaves a uniform matching of $2\kappa'$ points, $\kappa'\ge\kappa_c-\ell$ with $2\kappa_c=|S_c|$, which closes one or two given matchings. In the first case the partner of $z_s$ is uniform among $2\kappa'-2$ points; in the second, by Lemma~\ref{lem:edgeratio} (which bounds every $\delta_{xy}$ by an absolute constant), each point is the partner with probability at most $C/(2\kappa'-2)$. As $\kappa_c\ge N/(2k)$, this is $O(k/N)$. So the probability that $M_1^\circ x=y$ with $x$ short is $O(\ell k/N)$. There are $2h=O(N/k)$ points $x$.
\end{proof}

Inserting Lemma~\ref{lem:explore} in \eqref{eq:Rbound} gives
\[
 \E\bigl[|R-1|\bigm|\mathcal Z_U\bigr]\le\frac{C(1+N/\ell+\ell)}h+\frac{C\ell}{\sqrt h}=O\bigl(kN^{-1/10}+\sqrt k\,N^{-2/5}\bigr),
\]
which is \eqref{eq:Rerr}.\qed

\section{Common edges between crossed cells}\label{sec:collisions}

We prove input~(3) of Section~\ref{sec:block}. Fix a typical profile and $3\le k\le2b$. By inputs (1) and (2), already proved,
\begin{equation}\label{eq:lowerE}
 \PP(\mathcal E)\ge N^{-2k}.
\end{equation}

\subsection{One cell}
Let $S$ be a finite set, $|S|=K$ even, $M_1,M_2$ matchings of $S$, and $G$ uniform in $\mathcal G(S;M_1,M_2)$. Let $\mathsf E$ be a set of unordered pairs of distinct points of $S$, each point lying in at most $D$ of them, with $|\mathsf E|\le 3K$, and $q=|\mathsf E\cap(M_1\cup M_2)|$.

\begin{lemma}\label{lem:avoid}
Let $R\ge1$ with $4R+8\le K$, and $\eta=C_1(D(R+1)+q+R)/K$ with a suitable absolute constant $C_1$. If $\eta\le1$, then
\[
 \PP(G\cap \mathsf E=\emptyset)=\e^{-|\mathsf E|/K}+O\Bigl(\eta+\frac{4^R}{R!}\Bigr).
\]
\end{lemma}
\begin{proof}
Put $X=|G\cap \mathsf E|$ and $\lambda=|\mathsf E|/K\le3$. Let $s<R$ and condition on $s$ distinct edges $e_1,\dots,e_s$ of $\mathsf E$ belonging to $G$. Contracting them, the rest of $G$ is uniform in $\mathcal G(S_s;M_1^s,M_2^s)$, $|S_s|=K-2s$. Let $\mathsf E_s$ be the set of pairs of $\mathsf E$ inside $S_s$. Then $|\mathsf E_s|=|\mathsf E|-O(Ds)$, and at most $q+2s$ of its pairs lie in $M_1^s\cup M_2^s$, since a contraction creates at most one new edge in each $M_i$. By Lemma~\ref{lem:edgeratio},
\[
 \sum_{e\in \mathsf E_s}\PP(e\in G\mid e_1,\dots,e_s)=\frac{1}{K-2s-2}\sum_{e\in \mathsf E_s\setminus(M_1^s\cup M_2^s)}(1+\delta_e).
\]
The pairs with $\delta_e\ne0$ have both ends among the $2\mathsf m$ points on no common edge, so there are at most $2\mathsf mD$ of them, each with $|\delta_e|\le C/\mathsf m$: the sum of the $|\delta_e|$ is $O(D)$, \emph{whatever the number of common edges}. Hence the left side is $\lambda+O(\eta)$, uniformly in the history. Iterating, $\E(X)_r=(\lambda+O(\eta))^r$ for the falling factorial moments, $r\le R$, so that $|\E(X)_r-\lambda^r|\le r\eta(\lambda+\eta)^{r-1}$ (with $C_1$ adjusted). Now $\bigl|\ind_{\{X=0\}}-\sum_{r<R}(-1)^r(X)_r/r!\bigr|\le(X)_R/R!$, and $\lambda+\eta\le4$.
\end{proof}

\subsection{Two tail bounds for a uniform matching}
Let $G$ be a uniform matching of a set of $M$ points.

(a) If $Y$ is a function of $G$ which changes by at most $8$ when two edges of $G$ are replaced by two others, then $\PP(|Y-\E Y|\ge t)\le2\exp(-t^2/(64M))$. Indeed, reveal the partners of the points one edge at a time; two possible partners are exchanged by such a replacement, which maps the completions of one onto those of the other. So the martingale $\E[Y\mid\cdot]$ has $M/2$ steps bounded by $8$, and Azuma's inequality applies.

(b) If $F$ is a set of at most $3M$ pairs, and $12\le r\le M/4$, then $\PP(|G\cap F|\ge 2r)\le 2^{-r}$. Indeed $\E(|G\cap F|)_r\le|F|^r(M-2r)^{-r}\le6^r$, and Markov's inequality gives $6^r/(2r)_r\le(6/r)^r$.

\subsection{Adding one cell}
For a set $T$ of cells let $\mathcal D_T$ be the intersection of $\mathcal E$ with the event that no two crossed cells of $T$ have a common edge. So $\mathcal D_\emptyset=\mathcal E$ and $\mathcal D_{\rm all}=\mathcal S_\times\cap\mathcal E$. Let $\beta\notin T$, let $n_T$ be the number of cells of $T$ crossed with $\beta$, and $\mu_T=8n_T/(2k-1)^2\le2$.

\begin{lemma}\label{lem:onecell}
$\PP(\mathcal D_{T\cup\{\beta\}})=\e^{-\mu_T}\PP(\mathcal D_T)\bigl(1+O(N^{-1/10})\bigr)+O\bigl(\exp(-cN^{1/10})\bigr)$, uniformly.
\end{lemma}
\begin{proof}
Fix all matchings but $G_\beta$, and let $M_1,M_2$ be the matchings of $S_\beta$ given by the rests of the row and of the column of $\beta$. Given that the other lines are Hamiltonian, $\mathcal E$ means $G_\beta\in\mathcal G(S_\beta;M_1,M_2)$. For $\mathcal D_{T\cup\{\beta\}}$, $G_\beta$ must moreover avoid the set $\mathsf E$ of pairs $xy$ of $S_\beta$ whose vertices $u\ne v$ are joined in a cell of $T$ crossed with $\beta$. (In $\mathcal E$ there are no loops, and no common edge between two cells of one line.) A half-edge lies in at most $D=4k$ pairs of $\mathsf E$, since $u$ has degree $2k$ in all.

\emph{Exceptional events.} For a cell $c$ crossed with $\beta$ put $Y_c=\sum a_\beta(u)a_\beta(v)$, the sum over the edges $uv$ of $G_c$ with $u\ne v$ (loops are left out), and let $F_{i,c}$ $(i=1,2)$ be the set of pairs of half-edges of $c$, at distinct vertices $u,v$, such that $M_i$ matches a half-edge of $\beta$ at $u$ with one at $v$. Then $M_i$ does not depend on $G_c$, and $|F_{i,c}|\le 3M_c$. Let $\mathcal B$ be the event that for some such $c$, $|Y_c-\E Y_c|\ge N^{4/5}$ or $|G_c\cap F_{i,c}|\ge2r$ with $r=\lceil N^{1/10}\rceil$. By (a) and (b), applied to $G_c$ with all other matchings fixed, $\PP(\mathcal B)\le\exp(-cN^{1/10})$. The event $\mathcal B$ does not depend on $G_\beta$.

\emph{Outside $\mathcal B$.} If the other lines are Hamiltonian and the crossed cells of $T$ have no common edge, then no edge lies in two cells of $T$ crossed with $\beta$, and $|\mathsf E|=\sum_{c\in T\text{ crossed with }\beta}Y_c$. Here
\[
 \E Y_c=\frac{\bigl(\sum_va_ca_\beta\bigr)^2-\sum_va_c^2a_\beta^2}{2(M_c-1)},
\]
so by \eqref{eq:typical} $\E Y_c/M_\beta=\frac8{(2k-1)^2}+O(N^{-1/10}k^{-2})$. Hence $|\mathsf E|/M_\beta=\mu_T+O(N^{-1/10})$. Moreover $q=|\mathsf E\cap(M_1\cup M_2)|\le 8rk^2$. Lemma~\ref{lem:avoid}, with $K=M_\beta\ge N/k$, $R=r$, $\eta=O(k^3N^{-9/10})$, gives
\[
 \PP(G_\beta\text{ avoids }\mathsf E\mid G_\beta\in\mathcal G(S_\beta;M_1,M_2))=\e^{-\mu_T}\bigl(1+O(N^{-1/10})\bigr).
\]
Averaging over the other matchings outside $\mathcal B$, and bounding the contribution of $\mathcal B$ by $\PP(\mathcal B)$, gives the lemma.
\end{proof}

\begin{proof}[Proof of input (3)]
Add the $k^2$ cells one at a time. The sum of the numbers $n_T$ is the number of unordered crossed pairs, $k^2(k-1)^2/2$, so the sum of the $\mu_T$ is
\[
 \frac{4k^2(k-1)^2}{(2k-1)^2}=k^2-k-\frac14+\frac1{4(2k-1)^2}.
\]
The relative errors add up to $O(k^2N^{-1/10})=o(1)$, and the additive errors, at most $k^2\exp(-cN^{1/10})$, are negligible compared with $\e^{-k^2}\PP(\mathcal E)$ by \eqref{eq:lowerE}. This gives input (3), uniformly for $3\le k\le2b$.
\end{proof}

\section{Entropy and the equivalence with the product}\label{sec:entropy}

In this section we prove $\Col(K_N)\sim P_n$, following \TF{\S\S9--10}.

\subsection{Existence}
Ordered Hamiltonian decompositions of $K_N$ exist (Walecki): take the vertex set $\mathbb Z/2n\mathbb Z\cup\{\infty\}$ and, for $0\le i<n$, the cycle
\[
 \infty,\;i,\;i+1,\;i-1,\;i+2,\;i-2,\;\dots,\;i+n-1,\;i-n+1,\;i+n,\;\infty .
\]
The sums of consecutive vertices along the path from $i$ to $i+n$ are alternately $2i+1$ and $2i$, so for different $i$ the paths are disjoint; together with the edges at $\infty$ they cover $K_N$.

\subsection{Comparison of logarithms}
Fix an ordered Hamiltonian decomposition $\Fac$ of $K_N$ and let $\Fac_j$ be the union of $j$ colours chosen uniformly. For a cyclic word $w$ let $X_w(\Fac)$ be as in \TF{\S9}: the average, over the assignments of distinct colours to the distinct letters, of the number of closed sequences of distinct vertices whose edges have the colours prescribed by $w$.

\begin{proposition}\label{prop:comp}
There are a finite set $\mathcal W$ of cyclic words in which every letter occurs at least twice, and a constant $C$, such that uniformly in $\Fac$,
\[
 \sum_{j>b}^{n}\bigl(\E\log Z(\Fac_j)-\log z_{2j}\bigr)\le o(1)+\frac Cb\sum_{w\in\mathcal W}X_w(\Fac).
\]
\end{proposition}
\begin{proof}
This is the proof of \TF{Proposition~9.1}. It uses: the finite expansion of $\log(Z(H)/(\pmk p^N))$ when $\|B_H\|_{\op}\le j^{-1/3}$ (here Lemma~\ref{lem:zero}); the norm bound for $\mu_{2j}$ and for $\Fac_j$ (\TF{Lemma~4.2}); the shape of the coefficients (here Lemma~\ref{lem:shape}); and the inclusion probabilities of \TF{Proposition~4.1(5)}. Off the norm event, $\log(Z(\Fac_j)/(\pmk p^N))=O(N\log N)$ because $\Fac_j$ contains a Hamilton cycle. The computation with colours uses only that $\Fac$ is a $2$-factorization.
\end{proof}

\subsection{Coupling and typical paths}
Let $\delta_j=\frac12\E_{2j}|Z/z_{2j}-1|$, the total variation distance between $\mu_{2j}$ and its version biased by $Z/z_{2j}$. By Proposition~\ref{prop:conc}, $\sum_{j\ge b}^n\delta_j=o(1)$.

\begin{lemma}\label{lem:coupling}
Let $1\le k_0<k_1<n$. There are graphs $H_j\sim\mu_{2j}$ $(k_0\le j\le k_1)$ on the same space as a construction $G_{k_1},\dots,G_{k_0}$ started from $G_{k_1}=H_{k_1}$, removing a uniform Hamilton cycle at each step, such that $\PP(\exists j:H_j\ne G_j)\le\sum_{j=k_0}^{k_1-1}(\delta_{j+1}+\delta_{n-j})$.
\end{lemma}
\begin{proof}
Couple $H_{j+1}$ optimally with $H^*$ of law $\mu_{2j+2}$ biased by $Z$; they differ with probability $\delta_{j+1}$. Remove from $H^*$ a uniform Hamilton cycle $F$. By the bijection before \eqref{eq:inc}, $H^*\setminus F$ has law $\mu_{2j}$ biased by the number of Hamilton cycles of its complement, so its distance from $\mu_{2j}$ is $\delta_{n-j}$; couple it optimally with $H_j$. The construction removes $F$ if $G_{j+1}=H^*$, and another uniform Hamilton cycle of $G_{j+1}$ otherwise (it stops if there is none). Take a union bound.
\end{proof}

Let $\Qlaw$ be the law of the construction started at $G_n=K_N$.

\begin{proposition}\label{prop:typical}
Under $\Qlaw$ the construction reaches $G_b$ with probability $1-o(1)$, and in probability $\sum_{j>b}^n|Z(G_j)/z_{2j}-1|\to0$ and $f_b(G_b)\to1$.
\end{proposition}
\begin{proof}
For the first $b$ steps Lemma~\ref{lem:nearcomplete} applies to every graph: these steps do not fail and contribute $O(b^3/N)$. Let $G^{(1)}$ be the union of the first $b$ cycles, so that $G_{n-b}$ is its complement. By Lemma~\ref{lem:smallcounts} the law of these cycles is within $o(1)$ of the uniform law on ordered $b$-tuples of disjoint Hamilton cycles, under which $G^{(1)}$ has density $f_b/\E_{2b}f_b$ with respect to $\mu_{2b}$. This density tends to $1$ in $L^1$ by Proposition~\ref{prop:block}. So the law of $G_{n-b}$ is within $o(1)$ of $\mu_{2n-2b}$, and Lemma~\ref{lem:coupling} with $k_1=n-b$, $k_0=b$ gives $G_j=H_j$ for $b\le j\le n-b$ with probability $1-o(1)$. Now $\E\sum_{b<j\le n-b}|Z(H_j)/z_{2j}-1|=\sum2\delta_j\to0$, and $f_b(H_b)\to1$ in $L^2$ by Proposition~\ref{prop:block}.
\end{proof}

\subsection{Two early blocks}
Let $G^{(1)}$, $G^{(2)}$ be the unions of the first $b$ and of the next $b$ cycles.

\begin{proposition}\label{prop:two}
$\E_{\Qlaw}f_b(G^{(1)})f_b(G^{(2)})=1+o(1)$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:smallcounts} all ordered $2b$-tuples of disjoint Hamilton cycles have asymptotically the same probability under $\Qlaw$, and a uniform such tuple is a pair of independent uniform $b$-tuples conditioned to be disjoint from each other. For two $2b$-regular graphs $H,H'$ and a uniform permutation $\sigma$ of $[N]$ one has, uniformly,
\[
 \PP(\sigma H'\text{ and }H\text{ have no common edge})=(1+o(1))\,\e^{-2b^2}
\]
(this is the proof of \OF{Lemma~10.3}; see also \cite[Corollary~3.5]{HM}). As $f_b$ is invariant under relabelling, we may relabel the second tuple by $\sigma$; the conditioning on disjointness then changes the expectation only by a factor $1+o(1)$. Without it, the expectation is $(\E_{2b}f_b^2/\E_{2b}f_b)^2=1+o(1)$.
\end{proof}

\subsection{Lower bound}
Each successful sequence of the first $n-b$ cycles has $\Qlaw$-probability $\prod_{j>b}Z(G_j)^{-1}$ and can be completed in $\Col(G_b)$ ways. Hence
\[
 \frac{\Col(K_N)}{P_n}=\E_{\Qlaw}\Bigl[f_b(G_b)\prod_{j>b}^n\frac{Z(G_j)}{z_{2j}}\Bigr].
\]
The integrand is nonnegative and tends to $1$ in probability (Proposition~\ref{prop:typical}), so $\Col(K_N)\ge(1-o(1))P_n$.

\subsection{Upper bound}
Let $\U$ be the uniform law on ordered Hamiltonian decompositions of $K_N$, and $\Ent$ the relative entropy of the law of the first $n-b$ cycles under $\U$ with respect to their law under $\Qlaw$. It is finite, and
\begin{equation}\label{eq:kl}
 \Ent+\log\frac{\Col(K_N)}{P_n}=\E_{\U}\log f_b(G_b)+\sum_{j>b}^n\E_{\U}\log\frac{Z(G_j)}{z_{2j}}.
\end{equation}
Moreover, for every function $g\ge0$ of the first $n-b$ cycles, $\E_{\U}\log g\le\Ent+\log\E_{\Qlaw}g$.

\emph{Last block.} Under $\U$ the colours are exchangeable, so $G_b$ has the law of $G^{(1)}$ and of $G^{(2)}$. Hence, by Proposition~\ref{prop:two}, $2\E_{\U}\log f_b(G_b)=\E_{\U}\log\bigl(f_b(G^{(1)})f_b(G^{(2)})\bigr)\le\Ent+o(1)$.

\emph{Other terms.} By exchangeability $G_j$ has under $\U$ the law of $\Fac_j$ with $\Fac$ uniform. By Proposition~\ref{prop:comp} the sum in \eqref{eq:kl} is at most $o(1)+\frac Cb\sum_{w\in\mathcal W}\E_{\U}X_w$.

\emph{Short cycles.} We show $\E_{\U}X_w\le\Ent+O_w(1)$. Let $m$ be the length of $w$ and $s$ its number of letters. By exchangeability $\E_{\U}X_w=\E_{\U}Y$, where $Y$ counts the cycles with colour word $w$ when the letters name the first $s$ colours. By the variational inequality with $g=\e^Y$ it suffices that $\E_{\Qlaw}\e^Y=O(1)$. Under $\Qlaw$ these $s$ cycles have a bounded density with respect to independent uniform Hamilton cycles (Lemma~\ref{lem:smallcounts}), so we may take them independent. A counted cycle meets at most $M=m^22^{m-1}$ counted cycles (choose a vertex of the first, its position in the second, and follow the colours). Hence $Y\ge M\sigma$ implies that there are $\sigma$ vertex-disjoint counted cycles. There are at most $N^{m\sigma}/\sigma!$ choices of $\sigma$ disjoint cycles, and their edges of one colour must lie in the corresponding Hamilton cycle. By Lemma~\ref{lem:allsizes}, $\PP(Y\ge M\sigma)\le6^{m\sigma}/\sigma!$. Therefore $\E\e^Y=O(1)$.

\emph{Conclusion.} The three bounds give
\[
 \Ent+\log\frac{\Col(K_N)}{P_n}\le\frac\Ent2+O\Bigl(\frac\Ent b\Bigr)+o(1).
\]
With the lower bound this gives $\Ent=o(1)$, and then
\begin{equation}\label{eq:pd}
 \Col(K_N)\sim P_n .
\end{equation}

\section{Evaluation of the product}\label{sec:evaluation}

\begin{lemma}\label{lem:dense}
For $n/2\le j\le n$ put $p=j/n$ and $\kappa=(1-p)/p$. Uniformly,
\begin{equation}\label{eq:dense}
 \log z_{2j}=\log(\pmk p^N)+\frac{2\kappa+\kappa^2}{6N}+o(1/N).
\end{equation}
\end{lemma}
\begin{proof}
The structure is that of \TF{Lemma~11.1}; the computation of the low orders is shorter, since all linear forests with $k$ edges and $p_S$ paths have weights depending only on $k$ and $p_S$. By \eqref{eq:densez} we have to compute $\E\Lambda_G$, expectations being under $\mu_{2j}$. Note that $p\ge\frac12$. By \TF{Proposition~4.1(1),(4)}, for a set $S$ of at least three edges $\E\prod_{e\in S}Y_e=O(N^{-2})$, and for a product of boundedly many factors $Y_e$ in which $u$ edges occur exactly once, $\E\prod Y=O(N^{-\lceil u/2\rceil})$.

\emph{Orders one to four.} Write $W_G(t)=\sum_kw_kt^k$. By Lemma~\ref{lem:forest},
\[
 w_k=\frac{(N-k-1)!}{(N-1)!}\sum_{S}2^{p_S}\prod_{e\in S}Y_e,
\]
over the linear forests with $k$ edges. Then $w_1=0$. The sums of $Y_eY_f$ over paths of two edges and over pairs of disjoint edges are $-T/2$ and $T/4$, where $T=\sum_{x\ne y}Y_{xy}^2$, and their weights are $2$ and $4$; so $w_2=0$. Hence $[t^3]\log W_G=w_3$ and $[t^4]\log W_G=w_4$.

For a multigraph $Q$ let $I(Q)=\sum_\varphi\prod_{uv\in Q}Y_{\varphi(u)\varphi(v)}$, the sum over \emph{injective} maps. Because the row sums of $Y$ vanish, the sum of $\prod_SY_e$ over the copies of a forest is a combination of sums $I(Q)$ for multigraphs $Q$ of minimum degree at least two; the coefficients are those of \TF{Table~2}, of which we need the rows of linear forests. In the notation there, $D_3,D_4$ are edges of multiplicity three and four, $B_2$ is a triangle with one doubled edge, $P_{22}$ a path with two doubled edges, $T_{22}$ two disjoint doubled edges, $P_i$ a path with $i$ edges and $K_2$ an edge.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{l c c c}
\toprule
shape & $2^{p_S}$ & $C_3$ & $D_3$\\
\midrule
$P_3$ & $2$ & $-1/2$ & $1/2$\\
$P_2+K_2$ & $4$ & $1/2$ & $-1$\\
$3K_2$ & $8$ & $-1/6$ & $1/3$\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{l c c c c c c}
\toprule
shape & $2^{p_S}$ & $C_4$ & $B_2$ & $D_4$ & $P_{22}$ & $T_{22}$\\
\midrule
$P_4$ & $2$ & $-1/2$ & $3/2$ & $0$ & $1/2$ & $0$\\
$P_3+K_2$ & $4$ & $1/2$ & $-7/2$ & $1/2$ & $-1$ & $0$\\
$2P_2$ & $4$ & $1/4$ & $-3/2$ & $1/8$ & $-5/8$ & $1/8$\\
$P_2+2K_2$ & $8$ & $-1/2$ & $4$ & $-3/4$ & $3/2$ & $-1/8$\\
$4K_2$ & $16$ & $1/8$ & $-1$ & $3/16$ & $-3/8$ & $1/32$\\
\bottomrule
\end{tabular}
\end{center}

\emph{The sizes of the sums.} The row sums of $Y^{\circ2}=(Y_{xy}^2)$ are all equal to $d\kappa$, and those of $(Y^3_{xy})$ to $d\kappa(\kappa-1)$. So $T=Nd\kappa$, $I(D_3)=Nd\kappa(\kappa-1)$, $I(D_4)=O(N^2)$, $I(P_{22})=N(d\kappa)^2-I(D_4)=N^3\kappa^2+O(N^2)$ and $I(T_{22})=T^2-4I(P_{22})-2I(D_4)=O(N^4)$. Moreover $\E I(C_3)=O(N)$ and $\E I(C_4)=O(N^2)$, as products over distinct edges. Finally $Y_e^2=\frac{1-2p}pY_e+\kappa$, so that $I(B_2)$ is $\frac{1-2p}pI(C_3)$ plus $\kappa$ times the sum of $Y_{yz}Y_{zx}$ over distinct $x,y,z$, which equals $-T$; hence $\E I(B_2)=O(N^2)$.

\emph{Order three.} The coefficient of $I(D_3)$ in $\sum_S2^{p_S}\prod_SY_e$ is $1-4+\frac83=-\frac13$, and the term $I(C_3)$ is negligible after division by $N^3$. Hence $\E w_3=-\frac{\kappa(\kappa-1)}{3N}+O(N^{-2})$.

\emph{Order four.} The terms $C_4$, $B_2$, $D_4$ are $O(N^{-2})$ after division by $N^4$. The coefficient of $I(T_{22})$ is $\frac12-1+\frac12=0$, and that of $I(P_{22})$ is $1-4-\frac52+12-6=\frac12$. Hence $\E w_4=\frac{\kappa^2}{2N}+O(N^{-2})$.

\emph{Orders at least five.} By Lemma~\ref{lem:templates}, and after splitting $\homm(F,B)$ according to the coincidences of the vertices (which does not increase the number of components), it suffices to bound $N^{1-\chi}N^{-k}\E I(Q)$, where $Q$ has $k\ge5$ edges, $v$ vertices, $\chi$ components, no loop and minimum degree at least two. Each component has $v_c\le k_c$, with equality only for a cycle, and $I(Q)=O(N^v)$; let $u$ be the number of edges of $Q$ of multiplicity one, so that $\E I(Q)=O(N^{v-\lceil u/2\rceil})$. The exponent of $N$ is $(v-k)+1-\chi-\lceil u/2\rceil$. This is at most $-2$ if $\chi\ge3$; if $\chi=2$ and some component is not a cycle, or is a cycle of length at least three (then $u\ge3$); and also if $\chi=2$ and both components are doubled edges, which is impossible for $k\ge5$. Let $\chi=1$. A cycle has $u=k\ge5$. Otherwise $v\le k-1$; if $u=0$ then $Q$ has at most $k/2$ distinct edges, so $v\le\lfloor k/2\rfloor+1\le k-2$; if $u\ge1$ there is one factor $1/N$ from $u$ and one from $v-k$. So all these terms are $O(N^{-2})$.

Adding, $\E\Lambda_G=-\frac{\kappa(\kappa-1)}{3N}+\frac{\kappa^2}{2N}+o(1/N)=\frac{2\kappa+\kappa^2}{6N}+o(1/N)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By \eqref{eq:pd} it suffices to evaluate $P_n$. From \eqref{eq:inc},
\[
 P_n=\frac1{\Nr_n}\prod_{l=n/2+1}^nz_{2l}^2\quad(n\text{ even}),\qquad P_n=\frac{z_{n+1}}{\Nr_{n-1}}\prod_{l=(n+3)/2}^nz_{2l}^2\quad(n\text{ odd}).
\]
In both cases $n$ factors $\pmk$ appear. By \eqref{eq:dense}, the corrections add up to a Riemann sum with limit
\[
 \frac16\int_{1/2}^1\Bigl(2\frac{1-p}p+\Bigl(\frac{1-p}p\Bigr)^2\Bigr)\dif p=\frac1{12},
\]
and the errors add up to $o(1)$. The dense case of the enumeration of regular graphs, due to McKay and Wormald \cite{MWdense} (see also Liebenau and Wormald \cite{LW}), gives for even $r\in\{n,n-1\}$, with $\lambda=r/d$,
\[
 \Nr_r\sim\sqrt2\,\e^{1/4}\bigl(\lambda^\lambda(1-\lambda)^{1-\lambda}\bigr)^{nN}\binom dr^{N}.
\]
Replace each $z_{2l}$ by $\pmk(l/n)^N$. For $n$ even the result is $\pmk^n(\sqrt2\,\e^{1/4})^{-1}R_n^N(n!/n^n)^N$, where
\[
 R_n=\frac{2^n\,n!^3}{(n/2)!^2\,(2n)!}=\sqrt2\Bigl(1-\frac1{8n}+O(n^{-2})\Bigr)
\]
by Stirling's formula. For $n$ odd, using $n(\lambda\log\lambda+(1-\lambda)\log(1-\lambda))=-n\log2+\frac1{2n}+O(n^{-3})$ and $\binom{2n}{n-1}=\binom{2n}n\frac n{n+1}$, the same form is obtained with
\[
 R_n=\frac{n+1}2\cdot\frac{n!^3\,2^n}{((n+1)/2)!^2\,(2n)!}\Bigl(1+\frac1n\Bigr)\e^{-1/(2n)}\bigl(1+O(n^{-2})\bigr)=\sqrt2\Bigl(1-\frac1{8n}+O(n^{-2})\Bigr).
\]
So in both cases $R_n^N\sim2^{n+1/2}\e^{-1/4}$, and the product is asymptotic to $2^n\e^{-1/2}\pmk^n(n!/n^n)^N$. With the factor $\e^{1/12}$ from the corrections,
\[
 P_n\sim\e^{-5/12}\,(2\pmk)^n\Bigl(\frac{n!}{n^n}\Bigr)^N,
\]
which with \eqref{eq:pd} and $2\pmk=(2n)!$ proves \eqref{eq:main}.
\end{proof}

\section{Formal verification}\label{sec:formal}

\emph{Theorem~\ref{thm:main} is verified in Lean~4, without any hypothesis. Neither Corollary~\ref{cor:ratio} nor each lemma of this article is.}

\begin{sloppypar}
The formalisation uses Lean~4, version 4.36.0, and the library Mathlib. The sources are at \leanrepository, in the folder \texttt{hamilton-decompositions/lean}. The statement \leanname{HamiltonDecompositions.MainTheorem} is written in a file which imports Mathlib only: a Hamilton cycle is a connected graph on all the vertices in which every vertex has two neighbours, and a decomposition is a family of $n$ such graphs containing every pair of distinct vertices exactly once. The theorem \leanname{HamiltonDecompositions.mainTheorem} proves this statement and takes no argument. The development reuses those of \cite{OF} and \cite{TF}.

The development was audited by an AI agent which had written none of its files, on 23 and 24 December 2026; this is not a review by a human expert. On a fresh copy of the sources, with Mathlib already compiled, the project compiled with no error and no \leanname{sorry}. The command \texttt{\#print axioms} shows only the three standard axioms \leanname{propext}, \leanname{Classical.choice} and \leanname{Quot.sound}. The program \leanname{leanchecker} accepted all the $194$ modules which it was given, namely the $73$ of this project and the $121$ modules of the two earlier developments which the proof uses; Mathlib itself was not replayed. The audit also checked in Lean that the statement is equivalent to the one in which each cycle is the set of edges of a closed walk satisfying Mathlib's \leanname{SimpleGraph.Walk.IsHamiltonianCycle}. These figures refer to the sources as they were at the time of the audit.
\end{sloppypar}

The arguments of Sections~\ref{sec:decoupling} and~\ref{sec:collisions} are written after those of the formal development, with other constants and error rates, and with one exception: the concentration bound~(a) of Section~\ref{sec:collisions} is proved here with a martingale and Azuma's inequality, and there with factorial moments and Markov's inequality. Elsewhere the formal development has the same architecture, with variants. In particular the final statements about one row (Section~\ref{sec:rows}) and about two matchings (Theorem~\ref{thm:H}) are the same, although their proofs differ. The following are \emph{not} verified in Lean as written here:
\begin{itemize}
\item Corollary~\ref{cor:ratio}, and the values of Table~\ref{tab:values} for $N=9$ and $11$;
\item the constants $6$ and $8$ of Lemmas~\ref{lem:allsizes} and~\ref{lem:edge}(1), where larger ones are obtained;
\item Lemma~\ref{lem:zero} with its explicit constants: it is proved with $\eta$ and $\ell_0$ whose existence only is asserted;
\item the expansion in cycles of Lemma~\ref{lem:cluster}: another route is followed, with Wick's formula and cofactors, in which only one of the two fields is interpolated;
\item the lemmas of Section~\ref{sec:concentration} on cumulants and shapes (Lemmas~\ref{lem:cumulant} and~\ref{lem:templates}): injective sums and factor by factor cumulants are used instead;
\item the rates of Proposition~\ref{prop:conc}: what is proved is that the errors add up to $o(1)$, with a weaker rate for dense degrees;
\item the identity \eqref{eq:sumsq}, of which only the inequality $\le$ is proved, and the equivalent of $\PP(\mathcal A)$ in input~(1), replaced by an upper bound and the exact formula for each cell;
\item Lemma~\ref{lem:acyc}, the uniformity of the contracted matching: it is not stated, and the vertices are contracted one at a time;
\item the Fourier inversion and the centre of Section~\ref{sec:rows}, and the Markov chain of Section~\ref{sec:matchings} with Lemma~\ref{lem:merge}: variants are used, a majorant function in the second case;
\item the rate in Section~\ref{sec:decoupling}: the error for each cell is $O(N^{-3/200})$, and the conclusion is obtained without a rate;
\item in Section~\ref{sec:collisions}, the concentration bound~(a); the constants of the bound~(b); the error of Lemma~\ref{lem:onecell}, which is $O(N^{-3/200})$; and the bound \eqref{eq:lowerE}, proved in the weaker form $N^{-6k^3}$;
\item Lemma~\ref{lem:coupling} and Proposition~\ref{prop:typical}: the lower bound uses no coupling;
\item the table of Section~\ref{sec:evaluation}: the same values are obtained from exact probabilities;
\item the statements taken from \cite{TF} (Section~\ref{ss:borrowed}) are not all verified in the form in which they are written there: they are formalised with the variants of that development.
\end{itemize}
This list comes from a comparison of statements, not from a line by line reading. A formal proof of Theorem~\ref{thm:main} would not certify the text, which has to be read on its own.

The formal development also contains a check in the kernel that $K_3$, $K_5$ and $K_7$ have $1$, $12$ and $5760$ ordered Hamiltonian decompositions.

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The written proof on which this article is based was produced with Neon. Claude (Anthropic; the models Opus~5.6 and Sonnet~5.6, used through Claude Code) was used to read that proof critically and correct it, to write this version, to prove part of the statements, and to write the formalisation in Lean, which was then audited by a further AI agent that had written none of its files. Theorem~\ref{thm:main} is verified in Lean without any hypothesis; neither Corollary~\ref{cor:ratio} nor each lemma of the text is (Section~\ref{sec:formal}). The author directed the work. No independent expert has reviewed the paper, and the companion article \cite{TF}, on which it depends, has not been refereed either.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}